\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\tr}{{\mathsf T}}
\newcommand{\bG}{\mathbf G}            % the real Grassmannian Gr_{2t}(R^{2a})
\newcommand{\SC}{S_{\CC}}              % complexified tautological bundle
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cX}{\mathcal X}
\newcommand{\cU}{\mathcal U}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\one}{\mathbf 1}

\hypersetup{pdfauthor={Wenchang Yang and Yi Wang},
 pdftitle={Real matrix spaces of high minimum rank at fixed corank}}

\begin{document}

\begin{center}
{\LARGE\bfseries Real matrix spaces of high minimum rank\\[3pt] at fixed corank\par}
\vspace{1em}
{\large Wenchang Yang and Yi Wang\par}
\vspace{.5em}
{\small December 2026\par}
\end{center}

\begin{abstract}
Let $M(n,c)$ be the largest dimension of a linear space of real $n\times n$ matrices in which every
nonzero matrix has corank less than $c$.  Over the complex numbers the corresponding number is $c^2$, the
codimension of the variety of matrices of corank at least $c$; let $\Delta(n,c)$ be the degree of this
variety and $\nu_2$ the $2$-adic valuation.  We prove that $M(n,c)\le c^2+\nu_2(\Delta(n,c))$ when $n$ and
$c$ are even, with a similar bound for even $c$ and odd $n$; the proof computes the $2$-adic valuation of an
index in the complex $K$-theory of a real Grassmannian.  It follows that, for fixed $c$, the number
$M(n,c)$ is comparable to one plus the largest $2$-adic valuation of the integers between $n-c$ and
$n+c$, that its maximum over $n\le N$ grows like $\log N$, and that its mean value over $n$ exists.  In
the other direction we show that, for fixed $c$ and all sufficiently large $n$, the equality $M(n,c)=c^2$
holds exactly when $\Delta(n,c)$ is odd, that is, when $n\equiv\pm c$ modulo twice the least power of two
which is at least $c$; this is proved for all $n\ge c$ if $n$ or $c$ is even.  When
$\nu_2(\Delta(n,c))=1$ we find $M(n,c)=c^2+1$.
\end{abstract}

\begingroup
\renewcommand\thefootnote{}%
\endgroup

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}
The \emph{corank} of a square matrix $A$ of size $n$ is $\corank A=\dim\ker A=n-\rank A$.  For integers
$1\le c\le n$ we study the number
\[
    M(n,c)=\max\bigl\{\dim V:\ V\subseteq M_n(\RR)\text{ a linear subspace},\ \corank A<c\text{ for all }A\in V\setminus\{0\}\bigr\},
\]
the largest dimension of a real linear space of matrices in which every nonzero element has rank at least
$n-c+1$.  Two cases are trivial or classical.  For $c=n$ the condition is empty and $M(n,n)=n^2$.  For
$c=1$ the nonzero elements of $V$ are invertible, and Adams, Lax and Phillips \cite{ALP}, using the
theorem of Adams on vector fields on spheres \cite{Adams}, proved that
\begin{equation}\label{eq:rho}
    M(n,1)=\rho(n),\qquad \rho\bigl(2^{4\alpha+\beta}\,m\bigr)=8\alpha+2^\beta\quad(m\text{ odd},\ 0\le\beta\le3),
\end{equation}
the Hurwitz--Radon number of $n$.  In particular $M(n,1)$ depends only on the power of two dividing $n$;
it equals $1$ for odd $n$ and is unbounded.

Over the complex numbers the problem has a simple answer.  The matrices of corank at least $c$ form an
irreducible cone of codimension $c^2$ in $M_n(\CC)$, so every complex subspace of dimension greater than
$c^2$ contains a nonzero matrix of corank at least $c$, while a general subspace of dimension $c^2$ does
not.  The second statement holds over $\RR$ as well, so that
\[
     c^2\ \le\ M(n,c)\ \le\ nc ,
\]
the lower bound being due to Rees \cite{Rees} and the upper one obtained by restricting the matrices to a
fixed subspace of dimension $c$.  Let $\Delta(n,c)$ denote the degree of the projective variety of complex
$n\times n$ matrices of corank at least $c$, with $\Delta(n,n)=1$; explicitly
\begin{equation}\label{eq:degree-intro}
    \Delta(n,c)=\prod_{i=0}^{c-1}\prod_{j=0}^{c-1}\frac{n+j-i}{c+j-i}.
\end{equation}
If\/ $\Delta(n,c)$ is odd, a real linear space of dimension $c^2+1$ meets this variety in a real point,
because the nonreal intersection points come in conjugate pairs; hence $M(n,c)=c^2$ in that case
\cite{Rees,FK,NZ}.  This paper is concerned with two questions which this leaves open: how large
$M(n,c)$ can be for a fixed $c$, and whether the oddness of the degree is also necessary for
$M(n,c)=c^2$.

\subsection{Results}
Let $\nu=\nu_2$ be the $2$-adic valuation of nonzero rational numbers.  Our main tool is the following
upper bound, which measures the excess of $M(n,c)$ over the complex value by the valuation of the degree.

\begin{theorem}[Upper bound for even corank]\label{thm:upper-intro}
Let $c$ be even and $2\le c\le n$.  Then
\[
    M(n,c)\ \le\ U(n,c):=c+2\sum_{|j|<c}\Bigl\lceil\frac{c-|j|}{2}\Bigr\rceil\,\nu(n+j),
\]
and
\[
    U(n,c)=\begin{cases} c^2+\nu\bigl(\Delta(n,c)\bigr), & n\text{ even},\\[2pt]
            c(c+2)+\nu\bigl(\Delta(n,c+1)\bigr), & n\text{ odd}.\end{cases}
\]
In particular $M(n,c)\le c+c^2\log_2(n+c-1)$.
\end{theorem}

For $c=2$ and even $n$ the bound is $2+2\nu(n)$, which is a theorem of Causin
\cite[Theorem~3.5]{Causin}.  Simple comparisons between different pairs $(n,c)$ extend the theorem to odd
$c$ (Proposition~\ref{prop:all-parities}) and lead to the first answer.  Put
\[
    H_c(n)=\max_{|j|<c}\nu(n+j),\qquad w_c(j)=2\Bigl\lceil\frac{c-|j|}{2}\Bigr\rceil ,
\]
and let $j_\ast=j_\ast(n,c)$ be the offset $j$ with $|j|<c$ at which the maximum is attained; it is
unique, because between two integers of the same valuation there is one of greater valuation.

\begin{theorem}[Growth]\label{thm:growth}
For all $1\le c\le n$,
\[
    \max\bigl\{c^2,\ \rho\bigl(2^{H_c(n)}\bigr)\bigr\}\ \le\ M(n,c)\ \le\ w_c(j_\ast)\,H_c(n)+2c^2+5c .
\]
Consequently, for fixed $c$, the quantities $M(n,c)$ and $1+H_c(n)$ are bounded by constant multiples of
each other, and $M(n,c)=2H_c(n)+O_c(1)$ along every sequence of integers $n$ with $c-|j_\ast|\le2$.
\end{theorem}

The lower bound comes from a space of invertible matrices of the neighbouring size $n+j_\ast$, cut down or
enlarged to size $n$.  The theorem says that this simple construction already gives the right order of
magnitude at every $n$: for fixed $c$ the number $M(n,c)$ is large exactly when one of the integers
$n-c+1,\dots,n+c-1$ is divisible by a large power of two.  For instance $M(2^h+c-1,c)=2h+O_c(1)$, whereas
$M(2^h+c,c)=c^2$ for all large $h$ by the next theorem.  At $n=2^h$ the two bounds have leading terms
$2h$ and $2\lceil c/2\rceil h$.

For the second question, let $P_c$ be the least power of two with $P_c\ge c$.

\begin{theorem}[Attaining the complex value]\label{thm:attain}
For $1\le c\le n$, the degree $\Delta(n,c)$ is odd if and only if\/ $n\equiv c$ or $n\equiv-c$ modulo
$2P_c$.  For every $c$ there is $n_0(c)$ such that for all $n\ge n_0(c)$
\[
     M(n,c)=c^2\quad\Longleftrightarrow\quad\Delta(n,c)\text{ is odd}\quad\Longleftrightarrow\quad n\equiv\pm c\pmod{2P_c}.
\]
If\/ $n$ or $c$ is even, the equivalence holds for every $n\ge c$.  The set of integers $n$ with
$M(n,c)=c^2$ has natural density $2^{-1-\lfloor\log_2c\rfloor}$.
\end{theorem}

Thus, except possibly for finitely many pairs of odd numbers $(n,c)$ for each $c$, a real space can be
larger than every complex one precisely when the degree is even.  The proof gives one more dimension by
three different arguments, according to the parities of $n$ and $c$; two of them are explicit enough to
give further information.

\begin{theorem}[One more dimension]\label{thm:plusone}
Let $1\le c<n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If\/ $n-c$ is odd, then $M(n,c)\ge c^2+1$.  Moreover there is a linear space of real symmetric
$n\times n$ matrices of dimension $\binom{c+2}{2}-1$ in which every nonzero matrix has corank less than
$c$.
\item If\/ $n$ and $c$ are even and $\Delta(n,c)$ is even, then $M(n,c)\ge c^2+1$.
\item If\/ $\nu(\Delta(n,c))=1$, which happens exactly when $c$ is a power of two and
$n\equiv\pm(c+1)$ modulo $4c$, then $M(n,c)=c^2+1$.
\end{enumerate}
\end{theorem}

For $c=2$ part (c) applies to $n\equiv3,5$ modulo $8$ and gives $M(n,2)=5$; by part (a) the value $5$ is
attained by symmetric matrices.  For $n=5$ this is a five-dimensional space of symmetric $5\times5$
matrices whose nonzero elements have rank at least four.

Finally we describe the distribution of the values $M(n,c)$ for fixed $c$.

\begin{theorem}[Distribution]\label{thm:distribution}
Fix $c\ge1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $\max_{c\le n\le N}M(n,c)$ is bounded above and below by positive constant multiples of\/ $\log N$,
for $N\ge 2c$.
\item For every integer $d$ there are a power of two $N_d$ and an integer $n_d$ such that, for $n\ge n_d$,
whether $M(n,c)\ge d$ depends only on the residue of $n$ modulo $N_d$.
\item The limit $\mu_c=\lim_{N\to\infty}\frac1N\sum_{n=c}^NM(n,c)$ exists, and with
$\delta_c=2^{-1-\lfloor\log_2c\rfloor}$
\[
    c^2+1-\delta_c\ \le\ \mu_c\ \le\ \begin{cases}c^2+2c,& c\text{ even},\\ c^2+3c+2,& c\text{ odd}.\end{cases}
\]
\end{enumerate}
\end{theorem}

Table~\ref{tab:c2} lists, for $c=2$ and small $n$, the bounds which follow from the results of this paper.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}l*{18}{r}@{}}\toprule
$n$ & 2&3&4&5&6&7&8&9&10&11&12&13&14&15&16&17&18&19\\\midrule
lower bound & 4&5&5&5&4&8&8&8&4&5&5&5&4&9&9&9&4&5\\
upper bound & 4&5&6&5&4&9&8&9&4&5&6&5&4&12&10&12&4&5\\\bottomrule
\end{tabular}
\caption{Bounds for $M(n,2)$.  The lower bounds come from Theorems~\ref{thm:growth}
and~\ref{thm:plusone}; the upper bounds from Theorem~\ref{thm:upper-intro} and
Proposition~\ref{prop:SW}.  Where the two rows agree, $M(n,2)$ is determined.}\label{tab:c2}
\end{table}

\subsection{Methods}
\emph{The upper bound.}  Let $V$ be a space of $n\times n$ matrices whose nonzero elements have corank
less than $c$.  Restricting the elements of a basis of $V$ to a variable subspace $S\subset\RR^n$ of
dimension $c$ gives $\dim V$ sections of the bundle $\Hom(S,\RR^n)$ over the Grassmannian of $c$-planes,
and the hypothesis says exactly that these sections are linearly independent at every point.  For $c=1$
this is the classical reduction of the Hurwitz--Radon problem to a question about vector bundles over
projective space.  When $c=2t$ is even and the matrices are regarded as maps into an even-dimensional
space $\RR^{2b}=\CC^b$, the bundle $\Hom(S,\CC^b)$ is a complex vector bundle, and independent sections
of a complex vector bundle $E$ act on its exterior algebra by Clifford multiplication.  This forces the
class of the exterior algebra of $E$ in complex $K$-theory to be divisible by $2^{\lceil\dim V/2\rceil}$
(Lemma~\ref{lem:clifford}).  The Grassmannian $\Gr_{2t}(\RR^{2a})$ carries a Spin$^c$ structure, hence an
index homomorphism from its $K$-theory to the integers, and so a certain integer is divisible by this
power of two.  The main computation, Proposition~\ref{prop:index}, determines the $2$-adic valuation of
that integer: the index is expanded as a sum over the partitions contained in a rectangle, the term of
the full rectangle is computed from a section with a single zero, and all the other terms are shown to
be divisible by a higher power of two.  The result is the bound of Theorem~\ref{thm:upper-intro}.

\emph{One more dimension.}  When $n-c$ is odd we identify matrices with polynomials $F(X,Y)$ of degree
less than $n$ in each variable; rank is then the number of terms needed to write $F$ as a sum of products
$f(X)g(Y)$.  A nonzero polynomial divisible by $(X-Y)^{j}$ has rank at least $j+1$.  We take the
multiples of $(X-Y)^{n-c-1}$, which have rank at least $n-c$, and impose one differential condition and one
integral condition which together exclude rank $n-c$; the argument is an identity between Wronskians and
uses that $n-c$ is odd (Section~\ref{sec:odd}).  When $n$ and $c$ are even the gain comes from a
general position argument: a generic linear space of dimension equal to the codimension of a cone misses
the cone, and in the presence of a circle action whose fixed space and whose complement both admit such
spaces one can add one dimension (Lemma~\ref{lem:circle}).  We apply this to the splitting of real
matrices of size $2a$ into complex-linear and antilinear parts, and then repeatedly to block decompositions
of complex matrices (Section~\ref{sec:circle}).

\emph{Odd $n$ and odd $c$.}  Here we have no direct construction.  We show that a continuous odd map
from the sphere of dimension $c^2$ to the matrices of corank less than $c$ exists if and only if\/
$\Delta(n,c)$ is even (Theorem~\ref{thm:oddmaps}); this is a problem with a single obstruction, and the
obstruction is the parity of the degree.  An odd map is then turned into a linear
space of dimension $c^2+1$ at the price of increasing $n$ by a multiple of a fixed power of two, by an
elimination procedure which uses a space of orthogonal matrices of Hurwitz--Radon type
(Lemma~\ref{lem:linearize}).  This is why Theorem~\ref{thm:attain} is asserted only for large $n$ when
$n$ and $c$ are odd.

\emph{A bound from Stiefel--Whitney classes.}  The same sections over the product of a projective space
and a Grassmannian, studied in cohomology modulo two, give the bound $M(n,c)\le nc-|\lambda|$ for every
partition $\lambda$ in the $c\times(n-c)$ rectangle such that a certain Schur number is odd
(Proposition~\ref{prop:SW}).  The full rectangle gives the odd degree bound again, and the rectangle
without one corner gives the upper bound in Theorem~\ref{thm:plusone}(c).

\subsection{Related work}
The degrees of determinantal varieties and their parity are studied by Friedland and Krattenthaler
\cite{FK}, who also discuss the resulting bounds for real spaces of matrices; Neri and Zullo \cite{NZ}
survey the problem in the language of rank-metric codes over arbitrary fields, record the parity
criterion for square matrices, and ask for sharp bounds for rectangular matrices in general.  For minimum
rank $n-1$, that is $c=2$, upper bounds were obtained by Causin \cite{Causin} for even $n$ and by
Petrovi\'c \cite{Petrovic} for $n\equiv1$ modulo $4$.  The space of multiples of $(X-Y)^{n-c}$, which
has dimension $c^2$ and is the starting point of Section~\ref{sec:odd}, appears in work of Derksen
\cite{Derksen}; for $n-c=1$ the lower bound $c^2+1$ also follows from the nonsingular bilinear maps of Lam
\cite{Lam}, see \cite{SunDuLiu}.  Spaces of symmetric matrices of bounded rank are studied by Falikman,
Friedland and Loewy \cite{FFL} and by Friedland and Libgober \cite{FL}; the latter show that every
six-dimensional space of real symmetric $5\times5$ matrices contains a nonzero matrix of rank at most
three, and the five-dimensional space mentioned after Theorem~\ref{thm:plusone} shows that six cannot be
replaced by five (Remark~\ref{rem:FFL}).

\subsection{Organization and conventions}
Section~\ref{sec:prelim} contains elementary comparisons between the numbers $M(n,c)$, the complex
problem, the $2$-adic valuation of the degree, and the facts on symmetric functions which are used.
Section~\ref{sec:upper} proves Theorem~\ref{thm:upper-intro}.  Sections~\ref{sec:odd}, \ref{sec:circle}
and~\ref{sec:stable} treat the three cases of Theorem~\ref{thm:attain} and prove
Theorem~\ref{thm:plusone}.  Section~\ref{sec:growth} proves Theorems~\ref{thm:growth}
and~\ref{thm:distribution}.

Throughout, $\nu$ is the $2$-adic valuation, $\rho$ the Hurwitz--Radon function \eqref{eq:rho}, and for a
positive integer $q$
\[
     \tau_q(u)=\dist(u,2q\ZZ)\qquad(u\in\ZZ).
\]
We write $x_+=\max(x,0)$.  Partitions are denoted by Greek letters, $|\lambda|$ is the sum of the parts,
$\ell(\lambda)$ their number, $\lambda'$ the conjugate partition, and $(m^l)$ the rectangle with $l$ parts
equal to $m$; we write $\lambda\subseteq(m^l)$ if\/ $\ell(\lambda)\le l$ and $\lambda_1\le m$.  The value
of the Schur polynomial $s_\lambda$ at $N$ variables equal to one is written $s_\lambda(1^N)$.  All
$K$-groups are complex topological $K$-groups, and cohomology has coefficients in $\FF_2$ unless
stated otherwise.  ``Generic'' means outside a subset of measure zero of the parameter space in question.

\section{Preliminaries}\label{sec:prelim}

\subsection{Elementary comparisons}
The numbers $M(n,c)$ for different pairs $(n,c)$ are related by three simple operations: enlarging a
matrix by zero rows and columns, compressing it to a smaller size, and forming direct sums.

\begin{lemma}[Comparisons]\label{lem:compare}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $M(n,n)=n^2$ and $M(n,c)\le nc$ for $1\le c\le n$.
\item If\/ $1\le c'\le m$, $1\le c\le n$ and $|n-m|\le c-c'$, then $M(m,c')\le M(n,c)$.
\item If\/ $M(n,c)\ge d$ and $\rho(N)\ge d$, then $M(n+N,c)\ge d$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every nonzero matrix of size $n$ has corank less than $n$.  If\/ $V$ is a space whose nonzero elements
have corank less than $c$, the restriction of its elements to a fixed subspace of dimension $c$ of\/
$\RR^n$ is injective on $V$, since a matrix which vanishes on that subspace has corank at least $c$;
thus $\dim V\le\dim\Hom(\RR^c,\RR^n)=nc$.

(b) Let $V\subseteq M_m(\RR)$ be a space whose nonzero elements have corank less than $c'$.  If\/
$n\ge m$, send $A$ to the matrix of size $n$ with $A$ in the upper left corner and zeros elsewhere; this
increases the corank by $n-m$.  If\/ $n<m$, fix an injective linear map $J\colon\RR^n\to\RR^m$ and a
surjective one $\Pi\colon\RR^m\to\RR^n$ and send $A$ to $\Pi AJ$.  The kernel of\/ $\Pi AJ$ is the set of
$x$ with $AJx\in\ker\Pi$; its dimension is at most $\dim\ker(AJ)+\dim\ker\Pi\le\corank A+(m-n)$.  In
both cases a nonzero $A$ is sent to a matrix of corank less than $c'+|n-m|\le c$, which is not zero because
$c\le n$.  So the map is linear and injective on $V$, and its image has the required property.

(c) By \cite{ALP} there is a linear map $B\colon\RR^d\to M_N(\RR)$ with $B(x)$ invertible for
$x\ne0$.  If\/ $\phi\colon\RR^d\to M_n(\RR)$ is linear and injective with $\corank\phi(x)<c$ for $x\ne0$,
then the block diagonal matrices $\phi(x)\oplus B(x)$ form a space of dimension $d$ in $M_{n+N}(\RR)$, and
$\corank(\phi(x)\oplus B(x))=\corank\phi(x)$.
\end{proof}

In particular $M(n,c)$ is nondecreasing in $c$, and $M(n,c)\le M(n\pm1,c+1)$ whenever the right-hand
side is defined.

\subsection{The complex problem and the degree}
For $1\le c\le n$ let $\Sigma_c\subseteq M_n(\RR)$ and $\Sigma_c^{\CC}\subseteq M_n(\CC)$ be the sets of
matrices of corank at least $c$.  They are closed and invariant under multiplication by scalars.  We use
the following standard facts \cite[Lectures~12, 14, 18 and~19]{Harris}, \cite[Ch.~II]{ACGH}.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3em]
\item The matrices of corank exactly $j$ form a smooth locally closed submanifold of codimension $j^2$,
over $\RR$ and over $\CC$; at such a matrix $A$ the normal space is identified with
$\Hom(\ker A,\operatorname{coker}A)$.  More generally the $p\times p'$ matrices of rank $r$ form a
submanifold of codimension $(p-r)(p'-r)$.
\item For $c<n$ the image $\PP\Sigma_c^{\CC}$ of\/ $\Sigma_c^{\CC}\setminus\{0\}$ in the projective space
of dimension $n^2-1$ is an irreducible projective variety of codimension $c^2$, whose singular locus is
$\PP\Sigma_{c+1}^{\CC}$.
\item The degree of\/ $\PP\Sigma_c^{\CC}$ is the number $\Delta(n,c)$ of \eqref{eq:degree-intro}:
\begin{equation}\label{eq:degree}
    \Delta(n,c)=\prod_{i=0}^{c-1}\frac{(n+i)!\;i!}{(n-c+i)!\;(c+i)!}
       =\prod_{i=0}^{c-1}\prod_{j=0}^{c-1}\frac{n+j-i}{c+j-i}=s_{(c^c)}(1^n),
\end{equation}
see also \cite[Example~14.4.14]{Fulton} and \cite{FK}.  A general projective subspace of dimension $c^2$
meets $\PP\Sigma_c^{\CC}$ transversally in exactly $\Delta(n,c)$ points, none of them in
$\PP\Sigma_{c+1}^{\CC}$.
\end{enumerate}
The last equality in \eqref{eq:degree} is the hook-content formula (S3) below for the square partition
$(c^c)$: the cell in row $i$ and column $j$ has content $j-i$ and hook length $2c+1-i-j$, and the
substitution $j\mapsto c+1-j$ in the product of the hook lengths gives the denominator.  We put
$\Delta(n,n)=1$, in agreement with \eqref{eq:degree}.

\begin{proposition}[The complex value]\label{prop:complex}
Let $1\le c<n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item Every complex subspace of $M_n(\CC)$ of dimension greater than $c^2$ contains a nonzero matrix of
corank at least $c$, and a general complex subspace of dimension $c^2$ does not.
\item $M(n,c)\ge c^2$ \textup{(Rees \cite{Rees})}.
\item If\/ $\Delta(n,c)$ is odd, then $M(n,c)=c^2$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By (D2) and the projective dimension theorem \cite[Ch.~I, Theorem~7.2]{Hartshorne}, a projective
subspace of dimension at least $c^2$ meets $\PP\Sigma_c^{\CC}$.  For the second statement let $\mathcal G$
be the Grassmannian of projective subspaces of dimension $c^2-1$ and $\mathcal Z$ the set of pairs
$(p,L)$ with $L\in\mathcal G$ and $p\in L\cap\PP\Sigma_c^{\CC}$.  The subspaces through a given point form
a subvariety of codimension $n^2-c^2$ of\/ $\mathcal G$, so
$\dim\mathcal Z=(n^2-1-c^2)+\dim\mathcal G-(n^2-c^2)<\dim\mathcal G$, and the image $\mathcal B$ of\/
$\mathcal Z$ in $\mathcal G$ is a proper closed subvariety.  The subspaces outside $\mathcal B$ do not meet
$\PP\Sigma_c^{\CC}$.

(b) In each affine chart of\/ $\mathcal G$ the real points are Zariski dense, because a polynomial which
vanishes on $\RR^N$ vanishes on $\CC^N$.  Hence there is a real subspace $V\subseteq M_n(\RR)$ of dimension
$c^2$ whose complexification is not in $\mathcal B$; its nonzero elements have corank less than $c$.

(c) Let $V\subseteq M_n(\RR)$ have dimension $c^2+1$.  By (D3) there is a nonempty Zariski open set
$\mathcal O$ of projective subspaces of dimension $c^2$ which meet $\PP\Sigma_c^{\CC}$ in exactly
$\Delta(n,c)$ points.  If the projectivized complexification of\/ $V$ belongs to $\mathcal O$, its
intersection with $\PP\Sigma_c^{\CC}$ is a finite set with an odd number of elements which is invariant
under complex conjugation; so it contains a real point, that is, $V$ contains a nonzero matrix of
corank at least $c$.  In general $V$ is the limit of real subspaces $V_m$ of this kind, by the density
used in (b).  Choose $A_m\in V_m\cap\Sigma_c$ of norm one; a limit point of the sequence $(A_m)$ is a
matrix of norm one in $V\cap\Sigma_c$.  Hence $M(n,c)\le c^2$, and equality holds by (b).
\end{proof}

A second proof of (c), by Stiefel--Whitney classes, is given in Corollary~\ref{cor:SW}.

\subsection{The $2$-adic valuation of the degree}
We first record a small computation which is used twice.

\begin{lemma}\label{lem:Pi}
For $h\ge1$,
\[
   \nu\Bigl(\,\prod_{i=1}^{h}\prod_{j=1}^{h}(i+j-1)\Bigr)=h(h-1),\qquad
   \nu\Bigl(\,\prod_{i=1}^{h}\prod_{j=1}^{h+1}(i+j-1)\Bigr)=h^2 .
\]
\end{lemma}
\begin{proof}
Let $\Pi_h$ be the first product.  Since $\nu((2h)!)=h+\nu(h!)$, the number
$(2h)!/h!=\prod_{j=1}^h(h+j)$ has valuation $h$.  The second product is $\Pi_h\cdot(2h)!/h!$, and
$\Pi_{h+1}=\Pi_h\cdot\bigl((2h)!/h!\bigr)^2(2h+1)$.  The claims follow by induction from $\Pi_1=1$.
\end{proof}

\begin{lemma}[Valuation of the degree]\label{lem:dyadic}
For $1\le c\le n$,
\begin{align}
   \nu\bigl(\Delta(n,c)\bigr)&=\sum_{|j|<c}(c-|j|)\,\nu(n+j)-c(c-1)\label{eq:val-linear}\\
     &=\sum_{q=1,2,4,8,\dots}\bigl(\tau_q(c)-\tau_q(n)\bigr)_+ ,\label{eq:val-dyadic}
\end{align}
where $\tau_q(u)=\dist(u,2q\ZZ)$ and the sum is over the powers of two.
\end{lemma}
\begin{proof}
In \eqref{eq:degree} the factor $n+j$ of the numerator occurs for the $c-|j|$ pairs of indices with
difference $j$, and the denominator is the first product of Lemma~\ref{lem:Pi} with $h=c$.  This gives
\eqref{eq:val-linear}.

For \eqref{eq:val-dyadic} we use that $\nu(x)$ is the number of integers $e\ge1$ with $2^e\mid x$.  Thus
$\nu(\Delta(n,c))=\sum_{e\ge1}(N_e(n)-N_e(c))$, where $N_e(u)$ is the number of pairs $(i,j)$ with
$0\le i,j<c$ and $u+j-i\equiv0$ modulo $2^e$.  Fix $e$, put $Q=2^e$ and write $c=gQ+\sigma$ with
$0\le\sigma<Q$.  The number of integers in $[0,c)$ in a residue class $\varrho$ modulo $Q$ is
$g+\one_I(\varrho)$, where $I$ is the set of the classes of\/ $0,\dots,\sigma-1$.  Hence
\[
    N_e(u)=\sum_{\varrho\in\ZZ/Q}\bigl(g+\one_I(\varrho)\bigr)\bigl(g+\one_I(\varrho+u)\bigr)
          =Qg^2+2g\sigma+\bigl|I\cap(I-u)\bigr| ,
\]
and $N_e(n)-N_e(c)=|I\cap(I-n)|-|I\cap(I-c)|$.  If\/ $x\in[0,Q)$ is the residue of $u$, the cyclic
intervals $I$ and $I-u$, both of length $\sigma$, have $(\sigma-x)_++(\sigma+x-Q)_+$ common elements, and
a comparison of the four cases $\sigma\le Q/2$ or $\sigma>Q/2$, $x\le Q/2$ or $x>Q/2$ shows that
\[
   (\sigma-x)_++(\sigma+x-Q)_+=(2\sigma-Q)_++\bigl(\min(\sigma,Q-\sigma)-\min(x,Q-x)\bigr)_+ .
\]
For $u=c$ we have $x=\sigma$ and the last term vanishes.  Since
$\min(\sigma,Q-\sigma)=\dist(c,Q\ZZ)$ and $\min(x,Q-x)=\dist(u,Q\ZZ)$, we obtain
$N_e(n)-N_e(c)=(\tau_{Q/2}(c)-\tau_{Q/2}(n))_+$, and the sum over $e$ is \eqref{eq:val-dyadic}.
\end{proof}

\begin{corollary}\label{cor:dyadic}
Let $1\le c\le n$ and let $P_c$ be the least power of two with $P_c\ge c$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If\/ $n\equiv c$ modulo $2$, then $\nu(\Delta(n,c))$ is even.  If\/ $n\not\equiv c$ modulo $2$, then
$\Delta(n,c)$ is even.
\item $\Delta(n,c)$ is odd if and only if\/ $n\equiv c$ or $n\equiv-c$ modulo $2P_c$.
\item $\nu(\Delta(n,c))=1$ if and only if\/ $c$ is a power of two and $n\equiv\pm(c+1)$ modulo $4c$.
\item $\nu(\Delta(2a,2t))=2\,\nu(\Delta(a,t))$ for $1\le t\le a$.
\end{enumerate}
\end{corollary}
\begin{proof}
We use \eqref{eq:val-dyadic} and write $P=P_c$.  Note that $\tau_q(u)\equiv u$ modulo $2$ and
$0\le\tau_q(u)\le q$.

(a) Every nonzero summand is congruent to $c-n$ modulo $2$, which gives the first statement.  For the
second let $q_0=2^{\nu(c)}$.  Then $\tau_{q_0}(c)=q_0$, the largest possible value, while
$\tau_{q_0}(n)\equiv n\not\equiv c\equiv q_0$ modulo $2$; so $\tau_{q_0}(n)<q_0$ and the summand with
$q=q_0$ is positive.

(b) For $c=1$ we have $\Delta(n,1)=n$ and $P=1$.  Let $c\ge2$, so that $P/2<c\le P$, and suppose that
all summands vanish.  Put $\vartheta=\tau_P(n)=\dist(n,2P\ZZ)$.  Since $\tau_P(c)=c$, the summand with
$q=P$ gives $\vartheta\ge c>P/2$.  Then $\tau_{P/2}(n)=\dist(n,P\ZZ)=P-\vartheta$, while
$\tau_{P/2}(c)=P-c$; the summand with $q=P/2$ gives $P-\vartheta\ge P-c$.  Hence $\vartheta=c$, that is,
$n\equiv\pm c$ modulo $2P$.  Conversely let
$n\equiv\pm c$ modulo $2P$.  For $q\le P$ the number $2q$ divides $2P$, so $\tau_q(n)=\tau_q(c)$; for
$q>P$ we have $\tau_q(c)=c$ and $\tau_q(n)\ge\tau_P(n)=c$, because $2q\ZZ\subseteq2P\ZZ$.  All summands
vanish.

(c) Suppose that $\nu(\Delta(n,c))=1$.  By (a), $n\not\equiv c$ modulo $2$ and the summand with
$q_0=2^{\nu(c)}$ is positive; so it equals one and all the others vanish.  If $c$ were not a power of
two, we would have $c\ge3q_0$, hence $P\ge4q_0$ and $q_0<P/2$; but the summands with $q=P/2$ and $q=P$
cannot both vanish, since by the proof of (b) this forces $n\equiv\pm c$ modulo $2P$, in particular
$n\equiv c$ modulo $2$.  Hence $c=P=q_0$.  The summand with $q=c$ is $c-\dist(n,2c\ZZ)=1$, so
$n\equiv\pm(c-1)$ modulo $2c$, and modulo $4c$ the number $n$ is one of\/ $\pm(c-1)$, $\pm(c+1)$.  The
summand with $q=2c$ is $(c-\dist(n,4c\ZZ))_+$ and vanishes only in the second case.  Conversely, if $c$ is
a power of two and $n\equiv\pm(c+1)$ modulo $4c$, then the summands with $q<c$ vanish because
$\tau_q(c)=0$; the summand with $q=c$ is $c-(c-1)=1$; and for $q\ge2c$ we have
$\tau_q(n)\ge\dist(n,4c\ZZ)=c+1>c=\tau_q(c)$.

(d) $\tau_1(2u)=0$ and $\tau_{2q}(2u)=2\tau_q(u)$.
\end{proof}

\subsection{Symmetric functions}\label{ss:symfun}
We use the following facts about Schur polynomials; see \cite[Ch.~I, \S\S2--5]{Macdonald}.  Let
$e_i$ and $h_i$ be the elementary and the complete symmetric polynomials in variables
$p_1,\dots,p_N$.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em]
\item \emph{Generating functions.}  $\bigl(\sum_{i\ge0}e_iw^i\bigr)\bigl(\sum_{j\ge0}(-1)^jh_jw^j\bigr)=1$.
\item \emph{Jacobi--Trudi.}  $s_\lambda=\det\bigl(h_{\lambda_i-i+j}\bigr)_{1\le i,j\le\ell(\lambda)}$, with
$h_0=1$ and $h_m=0$ for $m<0$.  In $N$ variables $s_\lambda=0$ if\/ $\ell(\lambda)>N$, and
$s_{(m^N)}=(p_1\cdots p_N)^m$.
\item \emph{Hook-content formula.}  $s_\lambda(1^N)=\prod_{x\in\lambda}\dfrac{N+c(x)}{h(x)}$, where for the
cell $x$ in row $i$ and column $j$ the content is $c(x)=j-i$ and the hook length is
$h(x)=\lambda_i-j+\lambda'_j-i+1$.  The partitions $\lambda$ and $\lambda'$ have the same hook lengths and
opposite contents.
\item \emph{Complements.}  If\/ $\lambda\subseteq(m^N)$ and
$\hat\lambda=(m-\lambda_N,\dots,m-\lambda_1)$ is its complement in the rectangle, rotated by a half
turn, then $s_{\hat\lambda}(1^N)=s_\lambda(1^N)$.  This follows from Weyl's formula
$s_\lambda(1^N)=\prod_{1\le i<j\le N}(\lambda_i-\lambda_j+j-i)/(j-i)$.
\item \emph{Dual Cauchy identity.}
$\prod_{i=1}^{N}\prod_{l=1}^{N'}(1+p_iy_l)=\sum_\lambda s_\lambda(p)\,s_{\lambda'}(y)$, the sum being over
the partitions $\lambda\subseteq(N'^N)$.
\end{enumerate}
\section{The upper bound for even corank}\label{sec:upper}

In this section we prove Theorem~\ref{thm:upper-intro}, which we restate.

\begin{theorem}\label{thm:upper}
Let $c$ be even and $2\le c\le n$.  Then
\begin{equation}\label{eq:U}
    M(n,c)\ \le\ U(n,c):=c+2\sum_{|j|<c}\Bigl\lceil\frac{c-|j|}{2}\Bigr\rceil\,\nu(n+j),
\end{equation}
and
\begin{equation}\label{eq:U-degree}
    U(n,c)=\begin{cases} c^2+\nu\bigl(\Delta(n,c)\bigr), & n\text{ even},\\[2pt]
            c(c+2)+\nu\bigl(\Delta(n,c+1)\bigr), & n\text{ odd}.\end{cases}
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:upper}
Let $c$ be even and $2\le c\le n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $M(n,c)\le c+c^2\log_2(n+c-1)$.
\item Let $L$ be a linear map from a finite-dimensional real vector space $Z$ to $M_n(\RR)$, and let
$V\subseteq Z$ be a linear subspace with $\dim V>U(n,c)$.  Then there is a nonzero $u\in V$ with
$\corank L(u)\ge c$.
\end{enumerate}
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:upper}, assuming Theorem~\ref{thm:upper}]
(a) At most $c$ of the $2c-1$ consecutive integers $n+j$, $|j|<c$, are even; each of them is at most
$n+c-1$, so its valuation is at most $\log_2(n+c-1)$; and each coefficient
$2\lceil(c-|j|)/2\rceil$ is at most $c$.

(b) If the restriction of\/ $L$ to $V$ is not injective, a nonzero element $u$ of its kernel has
$\corank L(u)=n\ge c$.  Otherwise $L(V)$ is a subspace of\/ $M_n(\RR)$ of dimension greater than
$U(n,c)\ge M(n,c)$, and by the definition of\/ $M(n,c)$ it contains a nonzero matrix of corank at least $c$.
\end{proof}

Part (b) is a reformulation of the definition; it holds for every $c$ with $M(n,c)$ in the place of\/
$U(n,c)$.

\subsection{Notation and plan of the proof}\label{ss:plan}
Throughout this section
\[
    c=2t,\qquad n=2a+\epsilon,\quad\epsilon\in\{0,1\},\qquad b=a+\epsilon,\qquad s=a-t,\qquad r=t+\epsilon ,
\]
so that $1\le t\le a$, $s\ge0$ and $b=s+r$.  Let $\bG=\Gr_{2t}(\RR^{2a})$ be the Grassmannian of linear
subspaces of dimension $2t$ of\/ $\RR^{2a}$, a closed manifold of dimension $4ts$ (a point if\/ $s=0$).  Let
$S$ be its tautological bundle, of rank $2t$, and $S^\perp$ the orthogonal complement of\/ $S$ in the
trivial bundle $\RR^{2a}$, of rank $2s$.  We write $\SC=S\otimes_\RR\CC$, and for a complex vector
bundle $E$ and $z\in\ZZ$
\[
     \lambda_z(E)=\sum_{i\ge0}[\Lambda^iE]\,z^i\in K^0(\bG),\qquad\lambda_z(E\oplus E')=\lambda_z(E)\lambda_z(E').
\]
The same notation is used with an indeterminate $z$.

Let $V\subseteq M_n(\RR)$ be a linear space of dimension $d$ whose nonzero elements have corank less than
$c$.  The proof that $d\le U(n,c)$ has four steps.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2.2em]
\item The elements of\/ $V$ define $d$ sections of the complex vector bundle
$E=\Hom_\RR(S,\CC^b)\cong\SC^{\oplus b}$ which are linearly independent over $\RR$ at every point
(Lemma~\ref{lem:sections}).
\item The existence of such sections implies that the class $\lambda_1(E)=\lambda_1(\SC)^b$ of the
exterior algebra of\/ $E$ is divisible by $2^{\lceil d/2\rceil}$ in $K^0(\bG)$
(Lemma~\ref{lem:clifford}).
\item $\bG$ carries a homomorphism $\ind\colon K^0(\bG)\to\ZZ$ which takes the value $\pm1$ on
$\lambda_{-1}(\SC)^s$ (Lemma~\ref{lem:index}).
\item The integer $\ind\bigl(\lambda_1(\SC)^b\bigr)$ is not zero, and its $2$-adic valuation is
$2tr+\nu(D)$, where $D=s_{(t^s)}(1^b)$ (Proposition~\ref{prop:index}).
\end{enumerate}
Steps 2--4 give $\lceil d/2\rceil\le2tr+\nu(D)$, and an elementary computation identifies
$4tr+2\nu(D)$ with $U(n,c)$.

\subsection{Sections of a complex bundle}

\begin{lemma}\label{lem:sections}
Let $V\subseteq M_n(\RR)$ be a linear space of dimension $d$ whose nonzero elements have corank less than
$c=2t$.  Then the complex vector bundle $E=\Hom_\RR(S,\CC^b)$ over $\bG$ has $d$ continuous sections which
are linearly independent over $\RR$ at every point of\/ $\bG$.  Moreover $E\cong\SC^{\oplus b}$ as
complex vector bundles.
\end{lemma}
\begin{proof}
Regard $\RR^{2a}$ as the subspace of\/ $\RR^n=\RR^{2a+\epsilon}$ spanned by the first $2a$ basis vectors,
and $\RR^n$ as a subspace of\/ $\RR^{2b}=\RR^{2a+2\epsilon}$ in the same way; identify $\RR^{2b}$ with
$\CC^b$.  For $A\in V$ let $A^\flat\colon\RR^{2a}\to\CC^b$ be the restriction of\/ $A$ to $\RR^{2a}$,
followed by the inclusion.  The kernel of\/ $A^\flat$ is $\ker A\cap\RR^{2a}$, so
$\dim\ker A^\flat<2t$ for $A\ne0$.  Define the section $\sigma_A$ of\/ $E$ by
$\sigma_A(S)=A^\flat|_S$.  It depends linearly on $A$, and if\/ $\sigma_A$ vanishes at a point
$S\in\bG$, then $\ker A^\flat$ contains the subspace $S$ of dimension $2t$, whence $A=0$.  Thus the
sections belonging to a basis of\/ $V$ are linearly independent over $\RR$ at every point.

The complex structure of\/ $E$ comes from $\CC^b$.  We have $E=\Hom_\RR(S,\CC)^{\oplus b}$ and
$\Hom_\RR(S,\CC)=S^*\otimes_\RR\CC$, which is isomorphic to $\SC$ because the Euclidean metric
identifies $S^*$ with $S$.
\end{proof}

\subsection{Divisibility of the exterior algebra}

The following lemma is the mechanism which turns independent sections into a power of two.  For line
bundles over projective spaces it is the familiar relation between vector fields on spheres and
Clifford modules \cite{ABS}.

\begin{lemma}[Clifford multiplication]\label{lem:clifford}
Let $E$ be a complex vector bundle over a compact Hausdorff space $X$ which has $d$ continuous sections
that are linearly independent over $\RR$ at every point.  Then the class
$\lambda_1(E)=\sum_i[\Lambda^iE]$ is divisible by $2^{\lceil d/2\rceil}$ in $K^0(X)$.
\end{lemma}
\begin{proof}
Choose a Hermitian metric $\langle\ ,\ \rangle$ on $E$, complex linear in the first variable, and let
$g=\operatorname{Re}\langle\ ,\ \rangle$ be the corresponding real inner product.  Applying the
Gram--Schmidt process with respect to $g$ to the given sections, we obtain continuous sections
$v_1,\dots,v_d$ with $g(v_i,v_j)=\delta_{ij}$.

Let $\Lambda=\Lambda^\bullet E$ be the exterior algebra bundle with its induced Hermitian metric.  For
$v\in E_x$ let $\varepsilon_v$ be exterior multiplication by $v$ on $\Lambda_x$ and $\iota_v$ its adjoint.
These complex linear operators satisfy
\[
    \varepsilon_v\varepsilon_w+\varepsilon_w\varepsilon_v=0,\qquad\iota_v\iota_w+\iota_w\iota_v=0,\qquad
    \varepsilon_v\iota_w+\iota_w\varepsilon_v=\langle v,w\rangle .
\]
Hence $C_v=\varepsilon_v-\iota_v$ satisfies
$C_vC_w+C_wC_v=-\langle v,w\rangle-\langle w,v\rangle=-2g(v,w)$.  Put $C_i=C_{v_i}$ for $1\le i\le d$.
If\/ $d$ is odd, put in addition $C_{d+1}=\sqrt{-1}\,\gamma$, where $\gamma$ is $+1$ on the forms of even
degree and $-1$ on the forms of odd degree; since every $C_i$ with $i\le d$ changes the parity of the
degree, $\gamma$ anticommutes with it.  With $m=\lceil d/2\rceil$ we now have continuous complex linear
endomorphisms $C_1,\dots,C_{2m}$ of the bundle $\Lambda$ such that
\[
     C_iC_j+C_jC_i=-2\delta_{ij}\qquad(1\le i,j\le2m).
\]

Put $T_j=\sqrt{-1}\,C_{2j-1}C_{2j}$ for $1\le j\le m$.  The relations give $T_j^2=1$ and
$T_jT_l=T_lT_j$, and
\[
     C_{2j-1}T_j=-T_jC_{2j-1},\qquad C_{2j-1}T_l=T_lC_{2j-1}\quad(l\ne j).
\]
For a sequence of signs $\eta=(\eta_1,\dots,\eta_m)$ let $\Lambda_\eta\subseteq\Lambda$ be the common
eigenbundle on which $T_j=\eta_j$ for all $j$.  It is the image of the continuous projection
$\prod_j\frac12(1+\eta_jT_j)$ and therefore a vector bundle, and $\Lambda$ is the direct sum of the
$2^m$ bundles $\Lambda_\eta$.  The invertible operator $C_{2j-1}$ maps $\Lambda_\eta$ isomorphically onto
$\Lambda_{\eta'}$, where $\eta'$ is obtained from $\eta$ by changing the $j$-th sign.  Hence all the
bundles $\Lambda_\eta$ are isomorphic, and $[\Lambda]=2^m[\Lambda_\eta]$.
\end{proof}

\subsection{The index}

We use two standard facts from $K$-theory; see \cite[Ch.~II]{AtiyahK}, \cite[Ch.~IV]{Karoubi} and
\cite[Ch.~III and Appendix~D]{LM}.
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=3em]
\item \emph{The Koszul complex.}  Let $F$ be a complex vector bundle over a compact space $X$ and
$\sigma$ a section of\/ $F$ which does not vanish on a closed subset $Y$.  The complex
$(\Lambda^\bullet F,\ \sigma\wedge\ )$ is exact over $Y$ and defines a class $\kappa(F,\sigma)\in K^0(X,Y)$
whose image in $K^0(X)$ is $\lambda_{-1}(F)=\sum_i(-1)^i[\Lambda^iF]$.  If\/ $X$ is a closed ball in
$\RR^{2N}$ with boundary $Y$, $F$ is the trivial bundle with fibre $\CC^N$, and $\sigma$ is the
restriction of a real linear isomorphism $\RR^{2N}\to\CC^N$, then $\kappa(F,\sigma)$ generates
$K^0(X,Y)\cong\ZZ$ (Bott periodicity).
\item \emph{The index.}  Let $X$ be a closed manifold of even dimension with a Spin$^c$ structure.
There is a homomorphism $\ind\colon K^0(X)\to\ZZ$, the index of the Spin$^c$ Dirac operator with
coefficients in a vector bundle (equivalently, the direct image of the map from $X$ to a point), with the
following property.  If\/ $B\subseteq X$ is a closed coordinate ball and $\beta$ a generator of\/
$K^0(B,\partial B)\cong\ZZ$, then the image of\/ $\beta$ under
$K^0(B,\partial B)\cong K^0(X,X\setminus\operatorname{int}B)\to K^0(X)$ has index $\pm1$.
\end{enumerate}
By the index theorem $\ind(\xi)$ is the integral over $X$ of the Chern character of\/ $\xi$ multiplied by a
characteristic class of\/ $X$ with constant term one, and the Chern character of the image of\/ $\beta$ is
a generator of the top integral cohomology of\/ $X$; this gives the property in (K2).  The existence of a
Spin$^c$ structure is what makes the values of\/ $\ind$ integers \cite{AH}.

\begin{lemma}\label{lem:spinc}
The manifold $\bG=\Gr_{2t}(\RR^{2a})$ is orientable, and its second Stiefel--Whitney class is the
reduction modulo $2$ of an integral cohomology class.  Consequently $\bG$ admits a Spin$^c$ structure.
\end{lemma}
\begin{proof}
The tangent bundle of\/ $\bG$ is $\Hom(S,S^\perp)\cong S\otimes S^\perp$.  For real vector bundles $A$ and
$A'$ of ranks $p$ and $p'$ the splitting principle gives
\begin{align*}
   w_1(A\otimes A')&=p'\,w_1(A)+p\,w_1(A'),\\
   w_2(A\otimes A')&=p'\,w_2(A)+p\,w_2(A')+\tbinom{p'}{2}w_1(A)^2+\tbinom{p}{2}w_1(A')^2+(pp'-1)\,w_1(A)w_1(A').
\end{align*}
Indeed, if\/ $x_i$ and $y_j$ are the Stiefel--Whitney roots of\/ $A$ and $A'$, the roots of\/ $A\otimes A'$
are the $pp'$ classes $x_i+y_j$.  In their second elementary symmetric function a product $x_ix_{i'}$
with $i<i'$ occurs $p'^2$ times and a square $x_i^2$ occurs $\binom{p'}2$ times, which gives
$p'^2w_2(A)+\binom{p'}2(w_1(A)^2-2w_2(A))$; the terms in the $y_j$ are treated in the same way, and a
product $x_iy_j$ occurs once for every pair of distinct roots of the form $(x_i+y_{j'},\,x_{i'}+y_j)$,
that is, $pp'-1$ times.

For $A=S$ and $A'=S^\perp$ we have $p=2t$, $p'=2s$ and $w_1(S^\perp)=w_1(S)$, because $S\oplus S^\perp$ is
trivial.  Hence $w_1(T\bG)=0$ and
\[
     w_2(T\bG)=\bigl(s+t+1\bigr)\,w_1(S)^2=(a+1)\,w_1(S)^2 .
\]
Let $\ell=\det S$ and $\ell_\CC=\ell\otimes_\RR\CC$.  The real plane bundle underlying the complex line
bundle $\ell_\CC$ is $\ell\oplus\ell$, whose second Stiefel--Whitney class is $w_1(\ell)^2=w_1(S)^2$.
Since the second Stiefel--Whitney class of a complex line bundle is the reduction of its first Chern
class, $w_2(T\bG)$ is the reduction of\/ $(a+1)\,c_1(\ell_\CC)$.  An oriented manifold whose second
Stiefel--Whitney class lifts to an integral class admits a Spin$^c$ structure \cite[Appendix~D]{LM}.
\end{proof}

We fix a Spin$^c$ structure on $\bG$ and the corresponding homomorphism $\ind\colon K^0(\bG)\to\ZZ$ of
(K2); the dimension $4ts$ of\/ $\bG$ is even.  If\/ $s=0$, then $\bG$ is a point and $\ind$ is the
identity of\/ $K^0(\text{point})=\ZZ$.

\begin{lemma}\label{lem:index}
$\ind\bigl(\lambda_{-1}(\SC)^s\bigr)=\pm1$.
\end{lemma}
\begin{proof}
For $s=0$ the class is $1$.  Let $s\ge1$.  Fix a surjective linear map $\pi\colon\RR^{2a}\to\RR^{2s}=\CC^s$
and let $W=\ker\pi$, a point of\/ $\bG$.  Let $F=\Hom_\RR(S,\CC^s)$, a complex vector bundle of rank $2ts$
which is isomorphic to $\SC^{\oplus s}$ by the argument of Lemma~\ref{lem:sections}, and let $\sigma$ be
the section $\sigma(S)=\pi|_S$.  It vanishes only at $W$.  The subspaces which are graphs of linear maps
$h\colon W\to W^\perp$ form a coordinate neighbourhood of\/ $W$, with coordinate $h\in\Hom(W,W^\perp)$,
over which $S$ is trivialized by $w\mapsto w+h(w)$.  In these terms
$\sigma(h)=\pi\circ h\in\Hom_\RR(W,\CC^s)$, and $h\mapsto\pi\circ h$ is a real linear isomorphism
$\Hom(W,W^\perp)\to\Hom_\RR(W,\CC^s)$, because $\pi$ maps $W^\perp$ isomorphically onto $\CC^s$.

Let $B$ be a closed ball around $W$ in this chart.  By (K1) the class
$\kappa(F,\sigma)\in K^0(\bG,\bG\setminus\operatorname{int}B)\cong K^0(B,\partial B)$ is a generator, and
its image in $K^0(\bG)$ is $\lambda_{-1}(F)=\lambda_{-1}(\SC)^s$.  By (K2) its index is $\pm1$.
\end{proof}

\subsection{Exterior powers modulo torsion}

Let $R$ be the quotient of the ring $K^0(\bG)$ by its torsion subgroup, which is an ideal.  Since $\ZZ$ has no
torsion, $\ind$ factors through $R$.

\begin{lemma}\label{lem:AB}
There are unique elements $A_0=1,A_1,\dots,A_t$ and $B_0=1,B_1,\dots,B_s$ of\/ $R$ such that in $R[z]$
\begin{equation}\label{eq:AB}
    \lambda_z(\SC)=\sum_{i=0}^tA_i\,z^i(1+z)^{2(t-i)},\qquad
    \lambda_z(S^\perp_\CC)=\sum_{j=0}^sB_j\,z^j(1+z)^{2(s-j)} ,
\end{equation}
and they satisfy
\begin{equation}\label{eq:AB-inverse}
    \Bigl(\sum_{i=0}^tA_iw^i\Bigr)\Bigl(\sum_{j=0}^sB_jw^j\Bigr)=1\qquad\text{in }R[w].
\end{equation}
\end{lemma}
\begin{proof}
Let $\theta\in K^0(\bG)$ be the class of the complexification of the real line bundle $\det S$.  The
tensor square of a real line bundle is trivial, so $\theta^2=1$.  The element $\theta-1$ has rank zero and
is therefore nilpotent, $\bG$ being a finite complex \cite[Ch.~III]{AtiyahK}.  As
$(\theta-1)^2=-2(\theta-1)$, we get $(\theta-1)^m=(-2)^{m-1}(\theta-1)$ for $m\ge1$, and it follows that
$\theta-1$ is a torsion element: $\theta=1$ in $R$.

The wedge product and the metric give isomorphisms
$\Lambda^{2t-i}S\cong(\Lambda^iS)^*\otimes\det S\cong\Lambda^iS\otimes\det S$.  Hence
$[\Lambda^{2t-i}\SC]=\theta\,[\Lambda^i\SC]=[\Lambda^i\SC]$ in $R$: the polynomial
$\lambda_z(\SC)\in R[z]$, of degree $2t$ and with constant term $1$, has symmetric coefficients.  The
polynomials $z^i(1+z)^{2(t-i)}$, $0\le i\le t$, have symmetric coefficients as polynomials of degree $2t$,
and the term of lowest degree of the $i$-th one is $z^i$.  Thus the coefficients $A_0,A_1,\dots,A_t$ are
determined successively by comparing the coefficients of\/ $z^0,\dots,z^t$ in \eqref{eq:AB}, and the
remaining coefficients then agree by symmetry.  The same applies to $S^\perp$, of rank $2s$.

Since $S\oplus S^\perp$ is a trivial bundle of rank $2a$, we have
$\lambda_z(\SC)\lambda_z(S^\perp_\CC)=(1+z)^{2a}$, that is,
\[
    \sum_{l=0}^{a}\Bigl(\sum_{i+j=l}A_iB_j\Bigr)z^l(1+z)^{2(a-l)}=(1+z)^{2a}.
\]
By the uniqueness of such an expansion (for polynomials of degree $2a$), $\sum_{i+j=l}A_iB_j$ is $1$
for $l=0$ and $0$ for $l>0$.
\end{proof}

Setting $z=1$ and $z=-1$ in \eqref{eq:AB} we obtain
\begin{equation}\label{eq:lambda-pm}
    \lambda_1(\SC)=\sum_{i=0}^t4^{t-i}A_i,\qquad\lambda_{-1}(\SC)=(-1)^tA_t\qquad\text{in }R.
\end{equation}

Let $\Lambda_t=\ZZ[e_1,\dots,e_t]$ be the ring of symmetric polynomials in variables $p_1,\dots,p_t$, and
let
\[
     \ev\colon\Lambda_t\to R,\qquad \ev(e_i)=A_i\quad(1\le i\le t),
\]
be the ring homomorphism which substitutes the classes $A_i$ for the elementary symmetric polynomials.
One may think of\/ $p_1,\dots,p_t$ as formal roots: $\lambda_z(\SC)$ is the value of\/
$\prod_i\bigl((1+z)^2+p_iz\bigr)$.

\begin{lemma}\label{lem:ev}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $\ev(s_\alpha)=0$ for every partition $\alpha$ with $\alpha_1>s$.
\item $\ind\bigl(\ev(s_{(s^t)})\bigr)=\pm1$.
\item In $R$,
\begin{equation}\label{eq:expansion}
     \lambda_1(\SC)^b=\sum_{\alpha\subseteq(s^t)}4^{\,bt-|\alpha|}\;s_{\alpha'}(1^b)\;\ev(s_\alpha).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By (S1) and \eqref{eq:AB-inverse}, $\sum_j(-1)^j\ev(h_j)w^j$ is the inverse of\/ $\sum_iA_iw^i$,
which is $\sum_{j\le s}B_jw^j$.  Hence $\ev(h_j)=0$ for $j>s$.  If\/ $\alpha_1>s$, the first row of the
Jacobi--Trudi determinant (S2) consists of the polynomials $h_{\alpha_1},h_{\alpha_1+1},\dots$, which are
all mapped to zero.

(b) By (S2), $s_{(s^t)}=e_t^s$, so $\ev(s_{(s^t)})=A_t^s=(-1)^{ts}\lambda_{-1}(\SC)^s$ by
\eqref{eq:lambda-pm}.  Apply Lemma~\ref{lem:index}.

(c) By \eqref{eq:lambda-pm}, $\lambda_1(\SC)=\ev\bigl(\prod_{i=1}^t(4+p_i)\bigr)$.  In the dual
Cauchy identity (S5) with $N=t$ and $N'=b$ put $y_1=\dots=y_b=\frac14$ and multiply by $4^{bt}$; since
$s_{\alpha'}$ is homogeneous of degree $|\alpha|$,
\[
     \prod_{i=1}^t(4+p_i)^b=\sum_{\alpha\subseteq(b^t)}4^{\,bt-|\alpha|}\,s_{\alpha'}(1^b)\,s_\alpha(p).
\]
Now apply $\ev$ and use (a); recall that $s\le b$.
\end{proof}

\subsection{The valuation of the index}

By Lemma~\ref{lem:ev}, the integer $\ind(\lambda_1(\SC)^b)$ is a sum of terms indexed by the partitions
$\alpha\subseteq(s^t)$, and the term of the full rectangle is $\pm4^{tr}D$ with
\[
      D=s_{(t^s)}(1^b).
\]
We show that this term has a smaller $2$-adic valuation than all the others.  The point is the following
estimate for the coefficients.

\begin{lemma}\label{lem:dalpha}
For every partition $\alpha\subseteq(s^t)$,
\[
     \nu\bigl(s_{\alpha'}(1^b)\bigr)\ \ge\ \nu(D)-\bigl(ts-|\alpha|\bigr).
\]
\end{lemma}
\begin{proof}
Let $\kappa=(s^t)$ and let $\mu=(s-\alpha_t,\dots,s-\alpha_1)$ be the complement of\/ $\alpha$ in $\kappa$,
rotated by a half turn; thus $|\mu|=ts-|\alpha|$.  We first prove the identity
\begin{equation}\label{eq:dalpha}
    \frac{s_{\alpha'}(1^b)}{D}=\frac{s_\mu(1^t)\;s_{\mu'}(1^s)}{s_\mu(1^{2t+\epsilon})} .
\end{equation}
By the hook-content formula (S3), and since $\alpha$ and $\alpha'$ have the same hook lengths and
opposite contents,
\[
     \frac{s_{\alpha'}(1^b)}{s_\alpha(1^t)}=\prod_{x\in\alpha}\frac{b-c(x)}{t+c(x)} .
\]
The same holds for $\kappa$, with $s_\kappa(1^t)=1$ and $s_{\kappa'}(1^b)=D$.  Dividing, and using
$s_\alpha(1^t)=s_\mu(1^t)$ from (S4), we get
\[
     \frac{s_{\alpha'}(1^b)}{D}=s_\mu(1^t)\prod_{x\in\kappa\setminus\alpha}\frac{t+c(x)}{b-c(x)} .
\]
The half turn maps the cell $x=(i',j')$ of\/ $\kappa\setminus\alpha$ to the cell
$y=(t+1-i',\,s+1-j')$ of\/ $\mu$, and $c(x)=s-t-c(y)$; hence $t+c(x)=s-c(y)$ and
$b-c(x)=2t+\epsilon+c(y)$.  Finally, by (S3) again,
$\prod_{y\in\mu}\dfrac{s-c(y)}{2t+\epsilon+c(y)}=\dfrac{s_{\mu'}(1^s)}{s_\mu(1^{2t+\epsilon})}$.  This proves
\eqref{eq:dalpha}.

The number $s_{\mu'}(1^s)$ is a positive integer, because $\mu'$ has at most $s$ parts.  It therefore
suffices to show that
\begin{equation}\label{eq:mu-ratio}
     \nu\Bigl(\frac{s_\mu(1^{2t+\epsilon})}{s_\mu(1^t)}\Bigr)
       =\nu\Bigl(\,\prod_{y\in\mu}\frac{2t+\epsilon+c(y)}{t+c(y)}\Bigr)\ \le\ |\mu| .
\end{equation}
All the factors are positive, since $c(y)\ge1-t$ for the cells of a partition with at most $t$ parts.
Let $m(u)$ be the number of cells of\/ $\mu$ with content $u$.  Moving a cell one step to the left if its
content is positive, and one step up if it is negative, we see that
\begin{equation}\label{eq:diagonals}
     m(u')\ge m(u)\qquad\text{whenever $u'$ lies between $0$ and $u$.}
\end{equation}
The valuation in \eqref{eq:mu-ratio} is
$\sum_um(u)\,\nu(2t+\epsilon+u)-\sum_um(u)\,\nu(t+u)$.  In the first sum only the integers
$u\equiv\epsilon$ modulo $2$ contribute; for such $u$ put $u^\ast=(u+\epsilon)/2$, so that
$\nu(2t+\epsilon+u)=1+\nu(t+u^\ast)$.  The map $u\mapsto u^\ast$ is injective, and $u^\ast$ lies between $0$
and $u$ (if\/ $u\ge0$ then $u\ge\epsilon$ and $0\le u^\ast\le u$; if\/ $u<0$ then $u\le u^\ast\le0$).  By
\eqref{eq:diagonals},
\[
    \sum_{u\equiv\epsilon}m(u)\,\nu(t+u^\ast)\le\sum_{u\equiv\epsilon}m(u^\ast)\,\nu(t+u^\ast)\le\sum_um(u)\,\nu(t+u),
\]
where all sums are over the contents $u$ with $m(u)>0$ (then $m(u^\ast)>0$ as well, so that $t+u^\ast\ge1$),
and therefore the valuation in \eqref{eq:mu-ratio} is at most $\sum_{u\equiv\epsilon}m(u)\le|\mu|$.
\end{proof}

\begin{proposition}\label{prop:index}
The integer $\ind\bigl(\lambda_1(\SC)^b\bigr)$ is not zero, and
\[
      \nu\Bigl(\ind\bigl(\lambda_1(\SC)^b\bigr)\Bigr)=2tr+\nu(D),\qquad D=s_{(t^s)}(1^b).
\]
\end{proposition}
\begin{proof}
Apply $\ind$ to \eqref{eq:expansion}.  The numbers $\ind(\ev(s_\alpha))$ are integers.  For
$\alpha=(s^t)$ the term is $\pm4^{\,bt-ts}D=\pm4^{tr}D$ by Lemma~\ref{lem:ev}(b), of valuation
$2tr+\nu(D)$.  For every other $\alpha$ the valuation of the term is, by Lemma~\ref{lem:dalpha}, at least
\[
     2(bt-|\alpha|)+\nu(D)-(ts-|\alpha|)=2tr+\nu(D)+(ts-|\alpha|)>2tr+\nu(D).\qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:upper}}

Let $V$ be a space of dimension $d$ as in the theorem.  By Lemmas~\ref{lem:sections}
and~\ref{lem:clifford}, $\lambda_1(\SC)^b=\lambda_1(E)$ is divisible by $2^{\lceil d/2\rceil}$ in
$K^0(\bG)$, hence so is its index in $\ZZ$.  By Proposition~\ref{prop:index},
\begin{equation}\label{eq:d-bound}
     d\le2\lceil d/2\rceil\le4tr+2\nu(D).
\end{equation}
It remains to compute the right-hand side.  By (S3), the cell in row $i$ and column $j$ of the rectangle
$(t^s)$ having content $j-i$ and hook length $s+t+1-i-j$,
\[
    D=\prod_{i=1}^s\prod_{j=1}^t\frac{b+j-i}{s+t+1-i-j}
     =\prod_{i=1}^s\prod_{j=1}^t\frac{r+i+j-1}{i+j-1}
     =\prod_{j=1}^t\prod_{l=1}^r\frac{s+j+l-1}{j+l-1} .
\]
For the second expression replace $i$ by $s+1-i$, and then $j$ by $t+1-j$ in the denominator only.  The
second and the third expressions are both equal to
$\prod_{i\le s}\prod_{j\le t}\prod_{l\le r}\frac{i+j+l-1}{i+j+l-2}$, as one sees by carrying out the
product over $l$, respectively over $i$, first.  Replacing $j$ by $t+1-j$ in the numerator of the third
expression we get
\[
      D=\prod_{j=1}^t\prod_{l=1}^r(a+l-j)\ \Big/\ \prod_{j=1}^t\prod_{l=1}^r(j+l-1),
\]
and the denominator has valuation $tr-t$ by Lemma~\ref{lem:Pi}, in both cases $r=t$ and $r=t+1$.  Let
$m_\delta$ be the number of pairs $(j,l)$ with $1\le j\le t$, $1\le l\le r$ and $l-j=\delta$.  Then
\[
     \nu(D)=\sum_\delta m_\delta\,\nu(a+\delta)-(tr-t),\qquad\sum_\delta m_\delta=tr .
\]
If\/ $\epsilon=0$, then $m_\delta=t-|\delta|$ for $|\delta|<t$.  If\/ $\epsilon=1$, then $\delta$ ranges
from $1-t$ to $t$, and $m_\delta=t+\delta$ for $\delta\le0$, $m_\delta=t+1-\delta$ for $\delta\ge1$.  In
both cases
\[
     m_\delta=\Bigl\lceil\frac{c-|2\delta-\epsilon|}{2}\Bigr\rceil ,
\]
and the integers $2\delta-\epsilon$ obtained in this way are exactly the offsets in the sum \eqref{eq:U}
for which the integer $n+(2\delta-\epsilon)=2(a+\delta)$ is even.  The valuation of this integer is
$1+\nu(a+\delta)$, and the remaining offsets contribute nothing.  Hence
\[
    U(n,c)=2t+2\sum_\delta m_\delta\bigl(1+\nu(a+\delta)\bigr)=2t+2tr+2\bigl(\nu(D)+tr-t\bigr)=4tr+2\nu(D).
\]
Together with \eqref{eq:d-bound} this proves \eqref{eq:U}.

For \eqref{eq:U-degree} we use \eqref{eq:val-linear}.  If\/ $n$ is even, only even $j$ contribute to
\eqref{eq:U}, and for even $j$ the coefficient $2\lceil(c-|j|)/2\rceil$ equals $c-|j|$; thus
$U(n,c)=c+\nu(\Delta(n,c))+c(c-1)$.  If\/ $n$ is odd, only odd $j$ contribute, with coefficient
$c+1-|j|$.  In \eqref{eq:val-linear} for the pair $(n,c+1)$, which is admissible because $c<n$, the
additional offsets $j=\pm c$ and all even $j$ give odd integers $n+j$.  Hence
$U(n,c)=c+\nu(\Delta(n,c+1))+(c+1)c$.  \qed

\begin{example}\label{ex:Gr24}
Let $t=1$ and $a=2$, so that $\bG=\Gr_2(\RR^4)$ and $s=1$.  Here \eqref{eq:AB} reads
$\lambda_z(\SC)=(1+z)^2+A_1z$ with $A_1=[\SC]-2$, the expansion \eqref{eq:expansion} has two terms,
\[
     \lambda_1(\SC)^b=4^b+4^{b-1}\,b\,A_1 ,
\]
and $\ind(A_1)=\pm1$ by Lemma~\ref{lem:ev}(b).  Hence
$\ind(\lambda_1(\SC)^b)=4^b\ind(1)\pm4^{b-1}b$, and for the two possible values $b=2$ and $b=3$ this
integer has valuation $2b-2+\nu(b)$.  For $b=2$ this is $3$, and
\eqref{eq:d-bound} gives $M(4,2)\le6$; for $b=3$ it is $4$, and $M(5,2)\le8$.  (The second bound is
improved to $M(5,2)\le5$ in Section~\ref{sec:odd}.)
\end{example}

\begin{remark}\label{rem:sharp-trivial}
For $c=n$ the theorem is sharp: $U(n,n)=n^2=M(n,n)$ for even $n$, by \eqref{eq:U-degree}.  For $c=2$ and
even $n$ it gives $M(n,2)\le2+2\nu(n)$, the bound of\/ \cite{Causin}.  This bound is attained whenever
$\nu(n)\equiv3$ modulo $4$: then $\rho(n)=2\nu(n)+2$ by \eqref{eq:rho}, and
$\rho(n)=M(n,1)\le M(n,2)$.  For these $n$, for instance $n=8$, allowing the corank one does not
increase the dimension.
\end{remark}
\section{The case of odd $n-c$}\label{sec:odd}

Throughout this section $1\le c<n$ and $k=n-c$.  We construct, for odd $k$, a space of dimension
$c^2+1$ whose nonzero elements have rank at least $k+1$, and we prove an upper bound by
Stiefel--Whitney classes which shows that this dimension cannot be improved when
$\nu(\Delta(n,c))=1$.

\subsection{Matrices and polynomials in two variables}
We number the rows and columns of an $n\times n$ matrix from $0$ to $n-1$ and identify the matrix
$A=(a_{ij})$ with the polynomial
\[
     F_A(X,Y)=\sum_{i,j=0}^{n-1}a_{ij}X^iY^j ,
\]
so that $M_n(\RR)$ becomes the space of real polynomials of degree less than $n$ in each of the two
variables.  Symmetric matrices correspond to symmetric polynomials.  The \emph{rank} of a polynomial is
the rank of its matrix.

\begin{lemma}\label{lem:rankexp}
The rank of\/ $F$ is the least number $r$ of terms in an expression
\begin{equation}\label{eq:expression}
     F(X,Y)=\sum_{i=1}^rf_i(X)\,g_i(Y)
\end{equation}
with polynomials $f_i,g_i$ in one variable.  In an expression with $r=\rank F$ terms the polynomials
$f_1,\dots,f_r$ are linearly independent, and so are $g_1,\dots,g_r$.
\end{lemma}
\begin{proof}
An expression \eqref{eq:expression} with polynomials of degree less than $n$ is the same as a
decomposition $A=\sum_iu_iv_i^\tr$ of the matrix into $r$ matrices of rank at most one, $u_i$ and $v_i$
being the coefficient vectors of\/ $f_i$ and $g_i$; and in an expression with polynomials of arbitrary
degree one may delete from every $f_i$ and every $g_i$ the terms of degree at least $n$.  If\/
$f_1,\dots,f_r$ are linearly dependent, one of them can be eliminated and the number of terms reduced;
the same holds for the $g_i$.
\end{proof}

\begin{lemma}[Wronskians]\label{lem:wronskian}
If\/ $f_1,\dots,f_r\in\RR[Y]$ are linearly independent, their Wronskian
$W(f_1,\dots,f_r)=\det\bigl(f_i^{(l)}\bigr)_{0\le l<r,\,1\le i\le r}$ is not the zero polynomial.
\end{lemma}
\begin{proof}
Passing to another basis of the span of the $f_i$ multiplies the Wronskian by a nonzero constant, so we
may assume that the $f_i$ are monic of distinct degrees $\delta_1<\dots<\delta_r$.  The entry
$f_i^{(l)}$ is $\delta_i(\delta_i-1)\cdots(\delta_i-l+1)\,Y^{\delta_i-l}$ plus terms of lower degree.
Hence the coefficient of\/ $Y^{\delta_1+\dots+\delta_r-r(r-1)/2}$ in the Wronskian is the determinant of
the numbers $\delta_i(\delta_i-1)\cdots(\delta_i-l+1)$.  These are the values at $\delta_i$ of monic
polynomials of degree $l$, so the determinant equals the Vandermonde determinant
$\prod_{i<i'}(\delta_{i'}-\delta_i)\ne0$.
\end{proof}

\begin{lemma}[Vanishing on the diagonal]\label{lem:diagonal}
If\/ $F\ne0$ is divisible by $(X-Y)^m$, then $\rank F\ge m+1$.
\end{lemma}
\begin{proof}
Suppose that $r=\rank F\le m$, and take an expression \eqref{eq:expression} with $r$ terms.  For
$0\le l<r$ the polynomial $\partial_X^lF$ is divisible by $(X-Y)^{m-l}$ and $m-l\ge1$, so it vanishes for
$X=Y$:
\[
     \sum_{i=1}^rf_i^{(l)}(Y)\,g_i(Y)=0\qquad(0\le l<r).
\]
By Lemmas~\ref{lem:rankexp} and~\ref{lem:wronskian} the matrix of this system of linear equations for
$g_1,\dots,g_r$ is invertible over the field $\RR(Y)$.  Hence all $g_i$ vanish, and $F=0$.
\end{proof}

The polynomials $(X-Y)^kG$ with $G$ of degree less than $c$ in each variable form a space of dimension
$c^2$ whose nonzero elements have rank at least $k+1=n-c+1$.  This gives an explicit proof of the
inequality $M(n,c)\ge c^2$; the construction is due to Derksen \cite{Derksen}.

\subsection{One more dimension}
To gain a dimension we lower the order of vanishing on the diagonal by one, which makes room for
$2c+1$ further parameters, and remove $2c$ of them again by conditions which exclude the rank $k$.
Let $\cP_c$ be the space of polynomials of degree at most $c$ in each variable; its dimension is
$(c+1)^2$.

\begin{theorem}\label{thm:wronski}
Let $1\le c<n$ and suppose that $k=n-c$ is odd.  Let $V_{n,c}$ be the space of the polynomials
$(X-Y)^{k-1}G$ where $G\in\cP_c$ satisfies
\begin{equation}\label{eq:conditions}
    \bigl[(\partial_X-\partial_Y)G\bigr](Y,Y)=0\qquad\text{and}\qquad\int_{-1}^1G(Y,Y)\,dY=0 .
\end{equation}
Then $\dim V_{n,c}=c^2+1$ and every nonzero element of\/ $V_{n,c}$ has rank at least $k+1$.  Hence
$M(n,c)\ge c^2+1$.  The symmetric polynomials in $V_{n,c}$ form a space of dimension
$\binom{c+2}{2}-1$; it corresponds to a space of symmetric matrices.
\end{theorem}

In the first condition one differentiates first and then puts $X=Y$; the condition says that a
polynomial in $Y$ vanishes identically.

\begin{proof}
The elements of\/ $V_{n,c}$ have degree at most $k-1+c=n-1$ in each variable.

\emph{Dimension.}  The linear map $\Theta\colon G\mapsto[(\partial_X-\partial_Y)G](Y,Y)$ sends the monomial
$X^iY^j$ to $(i-j)Y^{i+j-1}$.  Its image is contained in the space of polynomials of degree at most $2c-2$,
because $i+j-1=2c-1$ only for $i=j=c$; and it contains $Y^l$ for $0\le l\le2c-2$, since one can write
$l+1=i+j$ with $0\le j<i\le c$.  Thus $\Theta$ has rank $2c-1$ and $\dim\ker\Theta=(c+1)^2-(2c-1)=c^2+2$.
The integral in \eqref{eq:conditions} is a linear form which does not vanish on the element $G=1$ of\/
$\ker\Theta$.  Therefore the polynomials $G$ satisfying \eqref{eq:conditions} form a space of dimension
$c^2+1$, and multiplication by $(X-Y)^{k-1}$ is injective.

\emph{Rank.}  Let $F=(X-Y)^{k-1}G$ be a nonzero element of\/ $V_{n,c}$.  By Lemma~\ref{lem:diagonal} its
rank is at least $k$.  Suppose that it is equal to $k$ and write $F=\sum_{i=1}^kf_i(X)g_i(Y)$ as in
Lemma~\ref{lem:rankexp}.  Put
\[
    \phi(Y)=G(Y,Y),\qquad\psi(Y)=(\partial_XG)(Y,Y),\qquad W=W(f_1,\dots,f_k)\ne0 .
\]
By the Leibniz rule, $\partial_X^l\bigl((X-Y)^{k-1}G\bigr)$ vanishes for $X=Y$ if\/ $l<k-1$, equals
$(k-1)!\,\phi$ there if\/ $l=k-1$, and equals $k!\,\psi$ if\/ $l=k$.  Comparing with the derivatives of the
expression $\sum_if_i(X)g_i(Y)$ we obtain
\begin{equation}\label{eq:system}
    \sum_{i=1}^kf_i^{(l)}g_i=\begin{cases}0,& 0\le l\le k-2,\\ (k-1)!\,\phi,& l=k-1,\end{cases}
    \qquad\qquad\sum_{i=1}^kf_i^{(k)}g_i=k!\,\psi .
\end{equation}
The first $k$ equations form a linear system for $(g_1,\dots,g_k)$ whose matrix is the Wronskian matrix.
By Cramer's rule $g_i=(k-1)!\,\phi\,W_i/W$, where $W_i$ is the cofactor of the entry $f_i^{(k-1)}$ in the
last row.  In particular $\phi\ne0$, since otherwise all $g_i$ would vanish.  Substituting into the last
equation of \eqref{eq:system} we find
\[
    k!\,\psi=(k-1)!\,\frac{\phi}{W}\sum_{i=1}^kf_i^{(k)}W_i=(k-1)!\,\frac{\phi\,W'}{W},
\]
because $\sum_if_i^{(k)}W_i$ is the determinant obtained from the Wronskian by differentiating its last
row, and this is the derivative $W'$ (differentiating any other row produces two equal rows).  Thus
\[
     k\,\psi\,W=\phi\,W' .
\]
So far only the divisibility by $(X-Y)^{k-1}$ has been used.  The first condition in
\eqref{eq:conditions} says that $(\partial_XG)(Y,Y)=(\partial_YG)(Y,Y)$, and therefore $\phi'=2\psi$.
Hence $k\,\phi'\,W=2\,\phi\,W'$, which means that the rational function $W^2/\phi^k$ has derivative zero:
\[
     W^2=\gamma\,\phi^k\qquad\text{for a constant }\gamma\ne0 .
\]
As $k$ is odd, $\phi(y)$ has the sign of\/ $\gamma$ at every real $y$ with $\phi(y)\ne0$.  A nonzero
polynomial which does not change sign has a nonzero integral over $[-1,1]$.  This contradicts the second
condition in \eqref{eq:conditions}.  Hence $\rank F\ge k+1$.

\emph{Symmetric polynomials.}  The symmetric polynomials in $\cP_c$ form a space of dimension
$\binom{c+2}2$.  For symmetric $G$ the first condition in \eqref{eq:conditions} holds automatically, the
second one is a nonzero linear condition, and $(X-Y)^{k-1}G$ is symmetric because $k-1$ is even.
\end{proof}

\begin{remark}\label{rem:wronski}
(a) The bound $k+1$ is attained: $G=X+Y$ satisfies \eqref{eq:conditions}, and $(X-Y)^{k-1}(X+Y)$ is
homogeneous of degree $k$, so its rank is at most $k+1$.

(b) For $k=1$ the symmetric part of\/ $V_{n,c}$ is the space of symmetric matrices $A$ of size $n=c+1$ with
$\operatorname{tr}(A\Omega)=0$, where $\Omega=\bigl(\int_{-1}^1Y^{i+j}dY\bigr)_{i,j}$ is a positive
definite matrix.  That it contains no matrix of rank one is clear, since
$\operatorname{tr}(vv^\tr\Omega)=v^\tr\Omega v>0$ for
$v\ne0$.  The theorem extends this observation to all odd $k$.

(c) For even $k$ the argument breaks down at the last step, and it must: if\/ $n\equiv c$ modulo $2P_c$,
then $M(n,c)=c^2$ by Proposition~\ref{prop:complex} and Corollary~\ref{cor:dyadic}.
\end{remark}

\subsection{A bound from Stiefel--Whitney classes}
The next result gives upper bounds which do not require $c$ to be even.  It is the analogue for
general $c$ of the classical Stiefel--Hopf bound for $c=1$.  We state it for continuous odd maps, that is,
maps $g$ of a sphere with $g(-x)=-g(x)$, since this costs nothing and is used in
Section~\ref{sec:stable}.  A linear space $V$ of dimension $d$ whose nonzero elements have corank less
than $c$ gives such a map: restrict a linear isomorphism $\RR^d\to V$ to the unit sphere.

We need the following description of the cohomology of the Grassmannian $\Gr_c(\RR^n)$ with
coefficients in $\FF_2$; see \cite{Borel} and \cite[\S\S6--7]{MS}.  Let $S$ be the tautological bundle
and $y_1,\dots,y_c$ its Stiefel--Whitney roots, so that $w_i(S)=e_i(y)$.  For a partition $\lambda$ with
at most $c$ parts, let $s_\lambda(y)\in H^{|\lambda|}(\Gr_c(\RR^n))$ be the value of the Schur polynomial
$s_\lambda$, written as a polynomial in $e_1,\dots,e_c$, at $e_i=w_i(S)$.
\begin{enumerate}[label=\textup{(G)},leftmargin=3em]
\item The classes $s_\lambda(y)$ with $\lambda\subseteq(k^c)$ form a basis of\/
$H^\ast(\Gr_c(\RR^n);\FF_2)$, and $s_\lambda(y)=0$ if\/ $\lambda_1>k$.
\end{enumerate}
Indeed, the ring $H^\ast(\Gr_c(\RR^n);\FF_2)$ is generated by the classes $w_i(S)$ and has dimension
$\binom nc$; the relation $w(S)\,w(\RR^n/S)=1$ and (S1) give $h_j(y)=w_j(\RR^n/S)=0$ for $j>k$, so that
$s_\lambda(y)=0$ for $\lambda_1>k$ by (S2); the remaining Schur classes span the ring, and their number is
$\binom nc$.

\begin{proposition}\label{prop:SW}
Let $1\le c<n$, $k=n-c$, and let $g\colon S^{d-1}\to M_n(\RR)$ be a continuous odd map such that
$\corank g(x)<c$ for all $x$.  If\/ $\lambda\subseteq(k^c)$ is a partition for which the integer
$s_{\lambda'}(1^n)$ is odd, then
\[
      d\le nc-|\lambda| .
\]
In particular $M(n,c)\le nc-|\lambda|$ for every such $\lambda$.
\end{proposition}
\begin{proof}
Let $L$ be the tautological line bundle over $\RP^{d-1}$ and $S$ the tautological bundle over
$\Gr_c(\RR^n)$.  Over the product $\RP^{d-1}\times\Gr_c(\RR^n)$ consider the bundle
$\Hom(L\otimes S,\RR^n)$, which is isomorphic to the sum of\/ $n$ copies of\/ $L\otimes S$, and its
section
\[
      \bigl([x],S\bigr)\ \longmapsto\ \bigl(\,x\otimes v\mapsto g(x)v\,\bigr)\qquad(v\in S).
\]
It is well defined because $g$ is odd, and it has no zeros because the kernel of\/ $g(x)$ does not contain
a subspace of dimension $c$.  Hence the top Stiefel--Whitney class of this bundle of rank $nc$ vanishes.
With $x=w_1(L)$ the Stiefel--Whitney roots of\/ $L\otimes S$ are $x+y_i$, so
\[
     0=w_{nc}\bigl((L\otimes S)^{\oplus n}\bigr)=\prod_{i=1}^c(x+y_i)^n
       =\sum_{\lambda\subseteq(n^c)}s_{\lambda'}(1^n)\;x^{nc-|\lambda|}\,s_\lambda(y) ;
\]
the last equality is the dual Cauchy identity (S5) with $N=c$, $N'=n$ and all variables of the second set
equal to $1/x$, multiplied by $x^{nc}$.  By the K\"unneth formula
$H^\ast(\RP^{d-1}\times\Gr_c(\RR^n))=\FF_2[x]/(x^d)\otimes H^\ast(\Gr_c(\RR^n))$, and by (G) the terms with
$\lambda_1>k$ vanish while the classes $s_\lambda(y)$, $\lambda\subseteq(k^c)$, are linearly independent.
Therefore
\[
     s_{\lambda'}(1^n)\,x^{nc-|\lambda|}=0\quad\text{in }\FF_2[x]/(x^d)\qquad\text{for every }\lambda\subseteq(k^c).
\]
If\/ $s_{\lambda'}(1^n)$ is odd this means that $nc-|\lambda|\ge d$.
\end{proof}

\begin{corollary}\label{cor:SW}
Let $g\colon S^{d-1}\to M_n(\RR)$ be as in Proposition~\textup{\ref{prop:SW}}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If\/ $\Delta(n,c)$ is odd, then $d\le c^2$.
\item If\/ $k\,\Delta(n,c)/2$ is an odd integer, then $d\le c^2+1$.
\item If\/ $\binom nc$ is odd, then $d\le nc-(n-c)$.
\end{enumerate}
The same bounds hold for $M(n,c)$ in the place of\/ $d$.
\end{corollary}
\begin{proof}
(a) Take $\lambda=(k^c)$, so that $nc-|\lambda|=c^2$ and $\lambda'=(c^k)$.  The complement of\/ $(c^k)$ in the
rectangle $(c^n)$ is $(c^c)$, so $s_{(c^k)}(1^n)=s_{(c^c)}(1^n)=\Delta(n,c)$ by (S4) and \eqref{eq:degree}.

(b) Take $\lambda=(k^{c-1},k-1)$, so that $nc-|\lambda|=c^2+1$; then $\lambda'$ is the rectangle $(c^k)$
without its last cell.  We compare the hook-content formulas (S3) of the two partitions.  The removed
cell has content $c-k$ and hook length $1$, and contributes the factor $n+c-k=2c$.  The hook lengths
$2,3,\dots,c$ of the other cells of the last row and $2,3,\dots,k$ of the other cells of the last column
are each lowered by one.  Hence
\[
     s_{\lambda'}(1^n)=s_{(c^k)}(1^n)\cdot\frac1{2c}\cdot c\cdot k=\frac{k\,\Delta(n,c)}{2}.
\]

(c) Take $\lambda=(k)$; then $s_{(1^k)}(1^n)=\binom nk=\binom nc$.
\end{proof}

Part (a) is a second proof of Proposition~\ref{prop:complex}(c), which extends it to continuous odd maps.
Other partitions occasionally give better bounds than Theorem~\ref{thm:upper} for small $n$: for
instance (c) gives $M(7,2)\le9$, and $\lambda=(7,2)$, for which $s_{\lambda'}(1^9)=1215$, gives
$M(9,2)\le9$, whereas $U(7,2)=U(9,2)=10$.

\begin{corollary}\label{cor:valone}
If\/ $\nu(\Delta(n,c))=1$, then $M(n,c)=c^2+1$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:dyadic}(c), $c$ is a power of two and $n\equiv\pm(c+1)$ modulo $4c$.  Then $k=n-c$
is odd: this is clear if\/ $c\ge2$, and for $c=1$ we have $n\equiv2$ modulo $4$.  Thus $k\,\Delta(n,c)/2$ is
odd, and Corollary~\ref{cor:SW}(b) gives $M(n,c)\le c^2+1$.  The opposite inequality is
Theorem~\ref{thm:wronski}.
\end{proof}

\begin{example}\label{ex:c2}
For $c=2$ we have $\Delta(n,2)=n^2(n^2-1)/12$, and $\nu(\Delta(n,2))=1$ exactly when $n\equiv\pm3$ modulo
$8$.  For these $n$ we get $M(n,2)=5$, and since $\binom{4}{2}-1=5$ the maximal dimension is attained by a
space of symmetric matrices.  The smallest cases are $n=3$, where one obtains a hyperplane in the
symmetric matrices (Remark~\ref{rem:wronski}(b)), and $n=5$: there is a five-dimensional space of
symmetric $5\times5$ matrices whose nonzero elements have rank at least $4$, and no six-dimensional
space of\/ $5\times5$ matrices with this property.
\end{example}

\begin{remark}\label{rem:FFL}
Falikman, Friedland and Loewy \cite{FFL} denote by $d(n,m,\RR)$ the least integer $l$ such that every
$l$-dimensional space of real symmetric $n\times n$ matrices contains a nonzero matrix of rank at most
$m$.  Friedland and Libgober \cite{FL} proved that $d(5,3,\RR)\le6$.  By Example~\ref{ex:c2},
$d(5,3,\RR)=6$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:plusone}\,\textup{(a)} and \textup{(c)}]
Part (a) is Theorem~\ref{thm:wronski}.  Part (c) is Corollary~\ref{cor:valone} together with
Corollary~\ref{cor:dyadic}(c).
\end{proof}
\section{The case of even $n$ and even $c$}\label{sec:circle}

\begin{theorem}\label{thm:circle}
Let $1\le t\le a$.  If\/ $\Delta(2a,2t)$ is even, then $M(2a,2t)\ge4t^2+1$.  Consequently
\[
     M(2a,2t)=4t^2\quad\Longleftrightarrow\quad\Delta(2a,2t)\text{ is odd}.
\]
\end{theorem}

The spaces of this section are not explicit: they are obtained by general position.  A general linear
space whose dimension equals the codimension of a cone meets the cone only in the origin.  One cannot
expect more from general position alone, but a symmetry helps: if a circle acts and the cone is
invariant, the intersections of a linear space with the cone come in circles, and this makes one more
dimension available (Lemma~\ref{lem:circle}).  The price is that the linear space has to be chosen
compatibly with the action, as the sum of a space of fixed vectors and of a complex space in the
complement, and each of the two summands must avoid the cone separately.  This leads to an induction
over a sequence of smaller and smaller spaces of block diagonal matrices.

\subsection{General position and the circle lemma}
Let $E$ be a finite-dimensional real vector space.  A \emph{cone of codimension at least $h$} in $E$ is a
closed subset $X\subseteq E$ which contains the origin, is mapped to itself by all real homotheties, and
is the union of finitely many smooth, locally closed submanifolds of\/ $E$ of codimension at least $h$.
If\/ $E$ is a complex vector space, a \emph{cone of complex codimension at least $h$} is a cone of
codimension at least $2h$ which is mapped to itself by multiplication with every complex number.  By (D1),
\begin{equation}\label{eq:sigma-cones}
\begin{minipage}{.86\textwidth}
\emph{$\Sigma_j$ is a cone of codimension at least $j^2$ in $M_n(\RR)$, and $\Sigma_j^{\CC}$ is a cone of
complex codimension at least $j^2$ in $M_n(\CC)$.}
\end{minipage}
\end{equation}

\begin{lemma}[General position]\label{lem:genpos}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item Let $X$ be a cone of codimension at least $h$ in $E$ and let $d\le h$.  The linear maps
$L\colon\RR^d\to E$ with $L^{-1}(X)=\{0\}$ form an open subset of\/ $\Hom_\RR(\RR^d,E)$ whose complement
has measure zero.
\item Let $E$ be complex, $X$ a cone of complex codimension at least $h$ in $E$, and $d\le h$.  The
complex linear maps $L\colon\CC^d\to E$ with $L^{-1}(X)=\{0\}$ form an open subset of\/
$\Hom_\CC(\CC^d,E)$ whose complement has measure zero.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The set is open because $X$ is closed and the condition need only be tested on the unit sphere of\/
$\RR^d$, which is compact.  The map $\Hom_\RR(\RR^d,E)\times S^{d-1}\to E$, $(L,x)\mapsto Lx$, is a
submersion, since already the variation of\/ $L$ at a fixed $x\ne0$ yields all of\/ $E$.  The inverse image of
a submanifold of codimension at least $h$ is therefore a submanifold of dimension at most
$\dim\Hom_\RR(\RR^d,E)+(d-1)-h<\dim\Hom_\RR(\RR^d,E)$, and its projection to $\Hom_\RR(\RR^d,E)$ has measure
zero.  The maps $L$ outside these finitely many null sets have the required property.

(b) The proof is the same, with the sphere replaced by the sets $\{y\in\CC^d:y_j=1\}$, $1\le j\le d$, of
real dimension $2d-2$: every nonzero $y$ is a complex multiple of an element of one of them.
\end{proof}

\begin{lemma}[Circle lemma]\label{lem:circle}
Let $E=E_0\oplus E_1$ be a real vector space, where $E_1$ carries a complex structure, and let the circle
group $\{\zeta\in\CC:|\zeta|=1\}$ act on $E$ by
\[
      \zeta\cdot(e_0+e_1)=e_0+\zeta^m e_1
\]
for a fixed integer $m\ne0$.  Let $X$ be a cone of codimension at least $h$ in $E$ which is invariant
under this action.  Suppose that there are a real linear map $L_0\colon\RR^{d_0}\to E_0$ and a complex
linear map $L_1\colon\CC^{d_1}\to E_1$ such that $L_0^{-1}(X)=\{0\}$ and $L_1^{-1}(X)=\{0\}$.  If
\[
      d_0+2d_1\le h+1 ,
\]
then there is a real linear map $L\colon\RR^{d_0}\oplus\CC^{d_1}\to E$ with $L^{-1}(X)=\{0\}$; in
particular $E$ contains a real linear subspace of dimension $d_0+2d_1$ which meets $X$ only in the origin.
\end{lemma}
\begin{proof}
We may assume $d_0\ge1$ and $d_1\ge1$.  Let $\mathcal Q$ be the set of pairs
$(L_0,L_1)\in\Hom_\RR(\RR^{d_0},E_0)\times\Hom_\CC(\CC^{d_1},E_1)$ with $L_0^{-1}(X)=\{0\}$ and
$L_1^{-1}(X)=\{0\}$.  It is open, as in the preceding proof, and not empty by hypothesis.  For
$(L_0,L_1)\in\mathcal Q$ consider $L(x,y)=L_0x+L_1y$, and suppose that $L(x,y)\in X$ for some
$(x,y)\ne0$.  Then $x\ne0$ and $y\ne0$, by the definition of\/ $\mathcal Q$.  Choose $j$ with $y_j\ne0$.
Since $X$ is invariant under positive homotheties and under the circle, and
\[
       \zeta\cdot L(x,y)=L_0x+\zeta^mL_1y=L(x,\zeta^my),
\]
where $\zeta^m$ runs through the whole circle, we may assume that $|x|=1$ and that $y_j$ is a positive
real number.  The set $Z_j$ of such pairs $(x,y)$ is a manifold of dimension
\[
     (d_0-1)+(2d_1-1)=d_0+2d_1-2\le h-1 .
\]
The map $\mathcal Q\times Z_j\to E$, $(L_0,L_1,x,y)\mapsto L_0x+L_1y$, is a submersion: varying $L_0$ at
$x\ne0$ gives all of\/ $E_0$, and varying the complex linear map $L_1$ at $y\ne0$ gives all of\/ $E_1$.
As in the proof of Lemma~\ref{lem:genpos}, the pairs $(L_0,L_1)\in\mathcal Q$ for which
$L(Z_j)$ meets $X$ form a set of measure zero.  Any pair in $\mathcal Q$ outside these $d_1$ null sets
gives the map $L$.
\end{proof}

Without the action one would need $d_0+2d_1\le h$.

\subsection{Real matrices of even size}
We identify $\RR^{2a}$ with $\CC^a$.  Every real linear endomorphism of\/ $\CC^a$ can be written uniquely as
\[
      z\longmapsto A_+z+A_-\bar z,\qquad A_+,A_-\in M_a(\CC).
\]
Thus $M_{2a}(\RR)=E_0\oplus E_1$, where $E_0\cong M_a(\CC)$ consists of the complex linear maps
($A_-=0$) and $E_1\cong M_a(\CC)$ of the antilinear ones ($A_+=0$).  The real corank of\/
$z\mapsto A_+z$ is twice the complex corank of\/ $A_+$, and the real corank of\/ $z\mapsto A_-\bar z$ is
twice the complex corank of\/ $A_-$.  Conjugation with the multiplication by a complex number $\zeta$ of
modulus one,
\[
      (\zeta\cdot A)(z)=\zeta^{-1}A(\zeta z)=A_+z+\zeta^{-2}A_-\bar z ,
\]
is an action of the circle on $M_{2a}(\RR)$ which preserves the corank, is trivial on $E_0$, and is the
multiplication by $\zeta^{-2}$ on $E_1$, for the complex structure of\/ $E_1$ given by the entries of\/
$A_-$.
Theorem~\ref{thm:circle} will follow from the circle lemma and the next proposition, which concerns
\emph{real} subspaces of the space of \emph{complex} matrices.

\begin{proposition}\label{prop:complexreal}
Let $1\le t\le a$.  If\/ $\Delta(a,t)$ is even, then $M_a(\CC)$ contains a real linear subspace of
dimension $2t^2+1$ whose nonzero elements have complex corank less than $t$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:circle}, assuming Proposition~\ref{prop:complexreal}]
Suppose that $\Delta(2a,2t)$ is even.  Then $t<a$, and $\Delta(a,t)$ is even by
Corollary~\ref{cor:dyadic}(d).  We apply Lemma~\ref{lem:circle} to $E=M_{2a}(\RR)=E_0\oplus E_1$ and
the cone $X=\Sigma_{2t}$, for which $h=4t^2$ by \eqref{eq:sigma-cones}.  For $L_0$ we take a
parametrization of the space of Proposition~\ref{prop:complexreal}, regarded as a subspace of\/ $E_0$; thus
$d_0=2t^2+1$.  For $L_1$ we take a parametrization of a complex subspace of\/ $M_a(\CC)$ of dimension
$d_1=t^2$ whose nonzero elements have corank less than $t$ (Proposition~\ref{prop:complex}(a)),
regarded as a subspace of\/ $E_1$.  Since $d_0+2d_1=4t^2+1=h+1$, the lemma gives a subspace of\/
$M_{2a}(\RR)$ of dimension $4t^2+1$ whose nonzero elements have corank less than $2t$.

If\/ $\Delta(2a,2t)$ is odd, then $M(2a,2t)=4t^2$ by Proposition~\ref{prop:complex}(c) for $t<a$, and
trivially for $t=a$.
\end{proof}

\subsection{Block diagonal matrices}
In the rest of this section $1\le t\le a$ are fixed.  A \emph{balanced decomposition} of an integer
$u\ge0$ into $q\ge1$ parts is a sequence of\/ $q$ integers with sum $u$, each equal to $\lfloor u/q\rfloor$
or to $\lceil u/q\rceil$; it is unique up to the order of the parts.  We write $f_q(u)$ for the sum of the
squares of its parts.

\begin{lemma}\label{lem:balanced}
Let $q\ge1$ and $u\ge0$ be integers.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $f_q(u)$ is the minimum of\/ $u_1^2+\dots+u_q^2$ over all nonnegative integers with
$u_1+\dots+u_q\ge u$.
\item The number of odd parts of a balanced decomposition of\/ $u$ into $q$ parts is
$\tau_q(u)=\dist(u,2q\ZZ)$.
\item If each part $e$ of a balanced decomposition of\/ $u$ into $q$ parts is replaced by the two numbers
$\lfloor e/2\rfloor$ and $\lceil e/2\rceil$, one obtains a balanced decomposition of\/ $u$ into $2q$ parts.
Consequently
\[
       2f_{2q}(u)=f_q(u)+\tau_q(u).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Lowering a positive $u_i$ decreases the sum of the squares, so we may assume $\sum_iu_i=u$; and if\/
$u_i\ge u_l+2$, replacing $(u_i,u_l)$ by $(u_i-1,u_l+1)$ decreases it too.

(b) Write $u=qg+\sigma$ with $0\le\sigma<q$; the parts are $g+1$ ($\sigma$ times) and $g$ ($q-\sigma$
times).  If\/ $g$ is even there are $\sigma$ odd parts, and $\sigma$ is the distance from $u$ to the
multiple $qg$ of\/ $2q$.  If\/ $g$ is odd there are $q-\sigma$ odd parts, and $q-\sigma$ is the distance
from $u$ to $q(g+1)$.

(c) The halves of\/ $g$ and of\/ $g+1$ all lie in $\{g/2,\,g/2+1\}$ if\/ $g$ is even, and in
$\{(g-1)/2,\,(g+1)/2\}$ if\/ $g$ is odd.  The formula follows from (b) and
$\lfloor e/2\rfloor^2+\lceil e/2\rceil^2=\frac12(e^2+1)$ for odd $e$, $=\frac12e^2$ for even $e$.
\end{proof}

For every power of two $q$ we choose a balanced decomposition $a=a_1+\dots+a_q$ in such a way that the
decomposition for $2q$ is obtained from that for $q$ by halving, as in Lemma~\ref{lem:balanced}(c):
$a_i=a_i'+a_i''$ with $a_i'=\lfloor a_i/2\rfloor$ and $a_i''=\lceil a_i/2\rceil$.  Let
\[
     \cE_q=\bigoplus_{i=1}^qM_{a_i}(\CC)\ \subseteq\ M_a(\CC)
\]
be the space of block diagonal matrices, and
\[
     \cX_q=\bigl\{A\in\cE_q:\ \corank A\ge t\bigr\}
          =\Bigl\{(A_1,\dots,A_q):\ \sum_i\corank A_i\ge t\Bigr\} .
\]
Blocks of size zero are allowed.  Thus $\cE_1=M_a(\CC)$, $\cX_1=\Sigma^{\CC}_t$, and
$\cE_{2q}\subseteq\cE_q$, $\cX_{2q}=\cX_q\cap\cE_{2q}$.  Writing the $i$-th block as
\[
     A_i=\begin{pmatrix}A_i'&B_i\\ C_i&A_i''\end{pmatrix},\qquad
     A_i'\in M_{a_i'}(\CC),\quad A_i''\in M_{a_i''}(\CC),
\]
we have $\cE_q=\cE_{2q}\oplus\cF_q$, where $\cF_q$ is the space of the families $(B_i,C_i)_{1\le i\le q}$
of off-diagonal blocks.  Conjugation with the diagonal matrix which is $1$ on the first $a_i'$ and $\zeta$
on the last $a_i''$ coordinates of every block maps $A_i$ to
\begin{equation}\label{eq:block-action}
     \begin{pmatrix}A_i'&\zeta^{-1}B_i\\ \zeta\,C_i&A_i''\end{pmatrix} .
\end{equation}
This is an action of the circle on $\cE_q$ which preserves $\cX_q$ and is trivial on $\cE_{2q}$.  We give
$\cF_q$ the complex structure in which the entries of the matrices $\overline{B_i}$ and $C_i$ are complex
coordinates; then, by \eqref{eq:block-action}, $\zeta$ acts on $\cF_q$ as the multiplication by $\zeta$.

\begin{lemma}\label{lem:codims}
Let $q$ be a power of two.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $\cX_q$ is a cone of complex codimension at least $f_q(t)$ in $\cE_q$.
\item With respect to the complex structure just defined, $\cX_q\cap\cF_q$ is a cone of complex
codimension at least
\[
      \beta_q:=f_{2q}(t)-\min\bigl(\tau_q(t),\tau_q(a)\bigr)
\]
in $\cF_q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\cX_q$ is closed and invariant under complex homotheties.  It is the union of the sets of
families $(A_i)$ with prescribed coranks $u_i$, where $\sum_iu_i\ge t$.  By (D1) each of these is a
complex submanifold of codimension $\sum_iu_i^2$, and $\sum_iu_i^2\ge f_q(t)$ by
Lemma~\ref{lem:balanced}(a).

(b) An element of\/ $\cF_q$ is a family of matrices
$\bigl(\begin{smallmatrix}0&B_i\\ C_i&0\end{smallmatrix}\bigr)$, where $B_i$ has $a_i'$ rows and $a_i''$
columns and $C_i$ has $a_i''$ rows and $a_i'$ columns; the corank of the $i$-th matrix is
$a_i-\rank B_i-\rank C_i$.  Since $\overline{B_i}$ and $B_i$ have the same rank, $\cX_q\cap\cF_q$ is, in
the coordinates $(\overline{B_i},C_i)$, closed, invariant under complex homotheties, and the union of the
complex submanifolds on which all the ranks are prescribed.  Consider one of them, and put
$\eta_i=a_i''-a_i'\in\{0,1\}$, so that $\eta_i=1$ exactly when $a_i$ is odd.  If\/
$\rank B_i=a_i'-v_i$ and $\rank C_i=a_i'-v_i'$, then by (D1) the $i$-th block contributes
\[
      v_i(v_i+\eta_i)+v_i'(v_i'+\eta_i)
\]
to the codimension, and the corank of the $i$-th block is $e_i=\eta_i+v_i+v_i'$.  Using
$v^2+v'^2\ge\lceil(v+v')^2/2\rceil$ one finds that the contribution is at least
\[
      \varphi_i(e_i),\qquad\text{where}\quad
      \varphi_i(e)=\Bigl\lceil\frac{e^2}{2}\Bigr\rceil-\eta_i\,\one_{\{e\text{ odd}\}} ;
\]
for $\eta_i=1$ this is $\lceil(e-1)^2/2\rceil+(e-1)=\lfloor e^2/2\rfloor$.  So the codimension of our
submanifold is at least $\sum_i\varphi_i(e_i)$, where $\sum_ie_i\ge t$, and it remains to prove that
\begin{equation}\label{eq:phi-min}
      \sum_{i=1}^q\varphi_i(e_i)\ \ge\ \beta_q\qquad\text{for all integers $e_i\ge0$ with }\sum_ie_i\ge t .
\end{equation}
For $e\ge1$ the difference $\varphi_i(e)-\varphi_i(e-1)$ is $e-1$ or $e$, whatever $\eta_i$ is.  Hence the
functions $\varphi_i$ are nondecreasing, and we may assume $\sum_ie_i=t$.  Moreover, if\/
$e_i\ge e_l+2$, replacing $(e_i,e_l)$ by $(e_i-1,e_l+1)$ changes the sum by at most
$-(e_i-1)+(e_l+1)\le0$.  After finitely many such steps the sequence $(e_i)$ is a balanced decomposition
of\/ $t$ into $q$ parts.  For such a sequence $\sum_i\lceil e_i^2/2\rceil=f_{2q}(t)$ by
Lemma~\ref{lem:balanced}(c), while the number of indices $i$ for which both $a_i$ and $e_i$ are odd is at
most $\min(\tau_q(a),\tau_q(t))$ by Lemma~\ref{lem:balanced}(b).  This proves \eqref{eq:phi-min}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:complexreal}}
For a power of two $q$ consider the statement
\begin{quote}
$\mathsf P(q)$: \emph{the space $\cE_q$ contains a real linear subspace of dimension $2f_q(t)+1$ which meets
$\cX_q$ only in the origin.}
\end{quote}
Since $f_1(t)=t^2$, the proposition asserts $\mathsf P(1)$.  By Lemma~\ref{lem:codims}(a), $2f_q(t)$ is the
dimension which general position provides, so $\mathsf P(q)$ asks for one more.  We apply
Lemma~\ref{lem:circle} to $E=\cE_q=\cE_{2q}\oplus\cF_q$ with the action \eqref{eq:block-action} and
$X=\cX_q$, so that $h=2f_q(t)$ and we need $d_0+2d_1=2f_q(t)+1$.  In $\cE_{2q}$ general position gives
real subspaces of dimension up to $2f_{2q}(t)$ which avoid $\cX_{2q}$, and in $\cF_q$ it gives complex
subspaces of dimension up to $\beta_q$ which avoid $\cX_q$ (Lemmas~\ref{lem:genpos}
and~\ref{lem:codims}).  We abbreviate $f_q=f_q(t)$ and recall from Lemma~\ref{lem:balanced}(c) that
\begin{equation}\label{eq:f-relation}
      2f_{2q}=f_q+\tau_q(t),\qquad\text{and hence}\quad\tau_q(t)\le f_{2q}\le f_q ,
\end{equation}
because $\tau_q(t)\le f_q$: every odd part of a balanced decomposition contributes at least $1$ to the
sum of the squares.

\emph{Claim 1.  If\/ $\tau_q(t)>\tau_q(a)$, then $\mathsf P(q)$ holds.}  Here $\beta_q=f_{2q}-\tau_q(a)$.
Take $d_1=\beta_q$ and $d_0=2f_q+1-2\beta_q$.  Then $0\le d_1\le f_{2q}\le f_q$, so that $d_0\ge1$,
and by \eqref{eq:f-relation}
\[
     d_0=2f_q+1-2f_{2q}+2\tau_q(a)=2f_{2q}+1-2\bigl(\tau_q(t)-\tau_q(a)\bigr)\le2f_{2q} .
\]
So both summands can be chosen in general position, and Lemma~\ref{lem:circle} applies.

\emph{Claim 2.  $\mathsf P(2q)$ implies $\mathsf P(q)$.}  Take for $L_0$ a parametrization of the subspace
of\/ $\cE_{2q}$ given by $\mathsf P(2q)$, so that $d_0=2f_{2q}+1$, and take $d_1=f_q-f_{2q}\ge0$.  By
\eqref{eq:f-relation},
\[
     d_1=f_{2q}-\tau_q(t)\le f_{2q}-\min\bigl(\tau_q(t),\tau_q(a)\bigr)=\beta_q ,
\]
so a complex subspace of dimension $d_1$ of\/ $\cF_q$ in general position avoids $\cX_q$.  As
$d_0+2d_1=2f_q+1$, Lemma~\ref{lem:circle} gives $\mathsf P(q)$.

Now suppose that $\Delta(a,t)$ is even.  By Lemma~\ref{lem:dyadic} there is a power of two $q$ with
$\tau_q(t)>\tau_q(a)$.  By Claim~1, $\mathsf P(q)$ holds, and by Claim~2 so do
$\mathsf P(q/2),\dots,\mathsf P(2),\mathsf P(1)$.  \qed

\begin{corollary}\label{cor:complexreal}
Let $1\le t\le a$.  The largest dimension of a real linear subspace of\/ $M_a(\CC)$ whose nonzero elements
have complex corank less than $t$ is equal to $2t^2$ if\/ $\Delta(a,t)$ is odd, and is at least $2t^2+1$
if\/ $\Delta(a,t)$ is even.
\end{corollary}
\begin{proof}
A complex subspace of dimension $t^2$ has real dimension $2t^2$, and for even $\Delta(a,t)$ we have
Proposition~\ref{prop:complexreal}.  Let $\Delta(a,t)$ be odd.  If\/ $t=a$ there is nothing to prove,
since $\dim_\RR M_a(\CC)=2t^2$.  If\/ $t<a$ and there were a real subspace of dimension $2t^2+1$ with the
property, the proof of Theorem~\ref{thm:circle} would give $M(2a,2t)\ge4t^2+1$; but $\Delta(2a,2t)$ is odd
by Corollary~\ref{cor:dyadic}(d), so that $M(2a,2t)=4t^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plusone}\,\textup{(b)}]
This is Theorem~\ref{thm:circle}.
\end{proof}

\section{Odd maps and the case of odd $n$ and odd $c$}\label{sec:stable}

When $n$ and $c$ are both odd we have no direct construction of a space of dimension $c^2+1$.  We
proceed in two steps.  First we determine when there is a \emph{continuous} odd map from the sphere
$S^{c^2}$ to the matrices of corank less than $c$: exactly when $\Delta(n,c)$ is even
(Theorem~\ref{thm:oddmaps}).  Then we show that a continuous odd map can be replaced by a linear one if
the size of the matrices is increased by a multiple of a suitable power of two
(Lemma~\ref{lem:linearize}).

Throughout this section $2\le c<n$ and $N=c^2$.  We write
\[
     \cU=M_n(\RR)\setminus\Sigma_c,\qquad\cY=M_n(\RR)\setminus\Sigma_{c+1},\qquad\cD=\Sigma_c\setminus\Sigma_{c+1} ,
\]
so that $\cD$, the set of matrices of corank exactly $c$, is a closed submanifold of codimension $N$ of
the open set $\cY$, and $\cU=\cY\setminus\cD$.  All three sets are invariant under $A\mapsto-A$.

\subsection{The topology of the complement}

\begin{lemma}\label{lem:topology}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $\cU$ is $(N-2)$-connected and $\cY$ is $N$-connected.
\item $\cD$ is connected, and its normal bundle $\mathcal N$ in $\cY$ is orientable.
\item Fix an orientation of\/ $\mathcal N$.  There is an isomorphism
$\kappa\colon\pi_{N-1}(\cU)\to\ZZ$ with the following property.  Let $B$ be an oriented closed ball of
dimension $N$ and $F\colon B\to\cY$ a smooth map which is transversal to $\cD$ and maps $\partial B$ into
$\cU$.  Then $F^{-1}(\cD)$ is finite and
\[
     \kappa\bigl([F|_{\partial B}]\bigr)=\sum_{x\in F^{-1}(\cD)}\epsilon_F(x),
\]
where $\epsilon_F(x)$ is $+1$ if the isomorphism $T_xB\to\mathcal N_{F(x)}$ induced by the differential of\/
$F$ preserves the orientations, and $-1$ otherwise.
\end{enumerate}
\end{lemma}

Since $\cU$ is simply connected, the elements of\/ $\pi_{N-1}(\cU)$ are the free homotopy classes of maps
from an oriented sphere of dimension $N-1$ to $\cU$; the sphere $\partial B$ is oriented as the boundary
of\/ $B$.

\begin{proof}
(a) We show that the complement of a cone $Z$ of codimension at least $h$ in a vector space $E$, in the
sense of Section~\ref{sec:circle}, is $(h-2)$-connected; this applies to $Z=\Sigma_c$ with $h=N$ and to
$Z=\Sigma_{c+1}$ with $h=(c+1)^2\ge N+2$, by \eqref{eq:sigma-cones}.  Let $i\le h-2$ and let
$\varphi\colon S^i\to E\setminus Z$ be continuous.  Extend $\varphi$ to a continuous map $\Phi$ of the
ball $D^{i+1}$ to $E$ which is constant along the radii in a collar $1-\theta\le|x|\le1$ of the boundary.
Let $2\eta>0$ be the distance from $\varphi(S^i)$ to $Z$, choose a smooth map
$\Phi_1\colon D^{i+1}\to E$ with $|\Phi_1-\Phi|<\eta$ and a smooth function $\chi\colon D^{i+1}\to[0,1]$
which is $1$ for $|x|\le1-\theta$ and $0$ near the boundary, and put
\[
     \Phi_v=(1-\chi)\,\Phi+\chi\,(\Phi_1+v)\qquad(v\in E,\ |v|<\eta).
\]
Then $\Phi_v=\varphi$ on the boundary, and in the collar $|\Phi_v-\Phi|<2\eta$, so that $\Phi_v$ avoids $Z$
there.  On the ball $|x|\le1-\theta$ we have $\Phi_v=\Phi_1+v$.  The map $(x,v)\mapsto\Phi_1(x)+v$ is a
submersion, hence the inverse image of each of the submanifolds which make up $Z$ has dimension at most
$(i+1)+\dim E-h<\dim E$, and for almost all $v$ the map $\Phi_1+v$ avoids $Z$.  For such $v$, $\Phi_v$ is an
extension of\/ $\varphi$ to the ball with values in $E\setminus Z$.

(b) By the singular value decomposition every matrix of corank $c$ is of the form
$O_1\operatorname{diag}(\sigma_1,\dots,\sigma_{n-c},0,\dots,0)\,O_2$ with orthogonal matrices $O_1,O_2$ and
$\sigma_i>0$.  As $c\ge1$, changing the sign of the last column of\/ $O_1$ or of the last row of\/ $O_2$
does not change the product; so $O_1$ and $O_2$ can be taken in the connected group $SO(n)$, and $\cD$
is connected.  By (D1), $\mathcal N=\Hom(K,C)$, where $K$ and $C$ are the bundles of kernels and of
cokernels over $\cD$, both of rank $c$.  If\/ $I$ denotes the bundle of images, the exact sequences
$0\to K\to\RR^n\to I\to0$ and $0\to I\to\RR^n\to C\to0$ give $w_1(K)=w_1(I)=w_1(C)$, and therefore
$w_1(\mathcal N)=c\,w_1(K)+c\,w_1(C)=0$.

(c) Let $u\in H^N(\cY,\cU;\ZZ)$ be the Thom class of the oriented normal bundle, transported to the pair
$(\cY,\cY\setminus\cD)$ by a tubular neighbourhood and excision.  Since $\cD$ is connected, the Thom
isomorphism shows that $z\mapsto\langle u,z\rangle$ is an isomorphism $H_N(\cY,\cU;\ZZ)\to\ZZ$
\cite[\S\S10--11]{MS}.  By (a) the boundary map $H_N(\cY,\cU;\ZZ)\to H_{N-1}(\cU;\ZZ)$ is an isomorphism,
and so is the Hurewicz map $\pi_{N-1}(\cU)\to H_{N-1}(\cU;\ZZ)$ \cite[Theorem~4.32]{Hatcher}; note that
$N-1\ge3$.  Let $\kappa$ be the composition of these three isomorphisms.  For $F$ as in the statement, the
Hurewicz image of\/ $[F|_{\partial B}]$ is the boundary of\/ $F_\ast[B,\partial B]$, so that
\[
     \kappa\bigl([F|_{\partial B}]\bigr)=\bigl\langle u,\,F_\ast[B,\partial B]\bigr\rangle .
\]
By transversality $F^{-1}(\cD)$ is a discrete subset of the compact set $B$ and does not meet $\partial B$.
The class $F_\ast[B,\partial B]$ is the sum of the classes $F_\ast[B_x,\partial B_x]$ of small balls $B_x$
around the points $x\in F^{-1}(\cD)$, and $F$ maps $B_x$ diffeomorphically onto a small disc transversal
to $\cD$, on which $u$ takes the value $\epsilon_F(x)$.
\end{proof}

\subsection{Continuous odd maps}

\begin{theorem}\label{thm:oddmaps}
Let $2\le c<n$.  There is a continuous odd map from the sphere $S^{c^2}$ to the set $\cU$ of real
$n\times n$ matrices of corank less than $c$ if and only if\/ $\Delta(n,c)$ is even.
\end{theorem}
\begin{proof}
If\/ $\Delta(n,c)$ is odd, there is no such map by Corollary~\ref{cor:SW}(a) with $d=c^2+1$.  Suppose
that $\Delta(n,c)$ is even.

\emph{Step 1: a linear map in general position.}  By (D3) the complex linear subspaces
$\Lambda\subseteq M_n(\CC)$ of dimension $N+1$ for which $\PP\Lambda$ meets $\PP\Sigma_c^{\CC}$ transversally
in exactly $\Delta(n,c)$ points, none of them in $\PP\Sigma_{c+1}^{\CC}$, form a subset of the
Grassmannian which contains a nonempty Zariski open set.  The real points are Zariski dense, so there is a real subspace
$\Lambda_\RR\subseteq M_n(\RR)$ of dimension $N+1$ whose complexification has this property.  The set of
the $\Delta(n,c)$ intersection points is invariant under complex conjugation; hence the number $m$ of
real intersection points, that is, of lines $\RR A\subseteq\Lambda_\RR$ with $A\in\Sigma_c$, is congruent to
$\Delta(n,c)$ modulo $2$.  Thus $m$ is even.  Let $\phi\colon\RR^{N+1}\to\Lambda_\RR$ be a linear
isomorphism and $f$ its restriction to the unit sphere $S^N$.  Then $f$ is odd, $f(S^N)\subseteq\cY$, and
$f^{-1}(\cD)$ consists of\/ $m$ pairs of antipodal points.  Moreover $f$ is transversal to $\cD$: at a real
intersection point $A=\phi(x)$ the transversality of the complex intersection says that
$\Lambda_\RR\otimes\CC$ and the complexification of\/ $T_A\cD$ span $M_n(\CC)$; hence
$\Lambda_\RR+T_A\cD=M_n(\RR)$, and since $\Lambda_\RR=\phi(T_xS^N)\oplus\RR A$ and $\RR A\subseteq T_A\cD$,
also $\phi(T_xS^N)+T_A\cD=M_n(\RR)$.

\emph{Step 2: signs.}  Fix orientations of\/ $S^N$ and of the normal bundle $\mathcal N$ of\/ $\cD$, and
define $\epsilon(x)=\epsilon_f(x)=\pm1$ for $x\in f^{-1}(\cD)$ as in Lemma~\ref{lem:topology}(c).  The
diffeomorphism $A\mapsto-A$ of\/ $\cY$ maps $\cD$ to itself and induces an automorphism of\/ $\mathcal N$,
which preserves or reverses the orientation everywhere because $\cD$ is connected; and the antipodal map
preserves or reverses the orientation of\/ $S^N$.  As $f$ commutes with these maps, there is a sign
$\varepsilon'\in\{1,-1\}$ such that
\begin{equation}\label{eq:antipodal-sign}
      \epsilon(-x)=\varepsilon'\,\epsilon(x)\qquad\text{for all }x\in f^{-1}(\cD).
\end{equation}

\emph{Step 3: pairing.}  We claim that one can choose one point from each of the $m$ antipodal pairs
and number the chosen points $x_1,\dots,x_m$ in such a way that
\begin{equation}\label{eq:pairs}
      \epsilon(x_{2i-1})+\epsilon(x_{2i})=0\qquad(1\le i\le m/2).
\end{equation}
If\/ $\varepsilon'=-1$, choose and number the points arbitrarily and then replace $x_{2i}$ by $-x_{2i}$
wherever \eqref{eq:pairs} fails.  If\/ $\varepsilon'=1$, the sign is the same at both points of a pair,
and it suffices to show that $\sum_{x\in f^{-1}(\cD)}\epsilon(x)=0$, since then exactly half of the pairs
have the sign $+1$.  Let $B_+\subset S^N$ be a closed ball whose boundary does not meet $f^{-1}(\cD)$ and
$B_-$ the closure of its complement.  The spheres $\partial B_+$ and $\partial B_-$ coincide and have
opposite orientations, so Lemma~\ref{lem:topology}(c) gives
\[
     \sum_{x\in B_+}\epsilon(x)=\kappa\bigl([f|_{\partial B_+}]\bigr)=-\kappa\bigl([f|_{\partial B_-}]\bigr)
        =-\sum_{x\in B_-}\epsilon(x) .
\]

\emph{Step 4: cancellation.}  Let $p\colon S^N\to\RP^N$ be the projection.  Since $N\ge3$, general
position provides pairwise disjoint smoothly embedded arcs $\bar\gamma_1,\dots,\bar\gamma_{m/2}$ in $\RP^N$
such that $\bar\gamma_i$ is the image of a path in $S^N$ from $x_{2i-1}$ to $x_{2i}$.  Thin closed tubular
neighbourhoods $\bar B_i$ of these arcs are pairwise disjoint closed balls, and
$p^{-1}(\bar B_i)$ is the disjoint union of a ball $B_i$ which contains $x_{2i-1}$ and $x_{2i}$ and of its
antipode $-B_i$; moreover $B_i\cap f^{-1}(\cD)=\{x_{2i-1},x_{2i}\}$.  By Lemma~\ref{lem:topology}(c)
and \eqref{eq:pairs},
\[
     \kappa\bigl([f|_{\partial B_i}]\bigr)=\epsilon(x_{2i-1})+\epsilon(x_{2i})=0 .
\]
Hence $f|_{\partial B_i}$ is homotopic to a constant map in $\cU$ and extends to a continuous map
$g_i\colon B_i\to\cU$.  Define $g\colon S^N\to\cU$ by $g=f$ outside the balls $\pm B_i$, by $g=g_i$ on
$B_i$, and by $g(x)=-g_i(-x)$ on $-B_i$.  This is a continuous odd map with values in $\cU$.
\end{proof}

\begin{remark}
In the language of obstruction theory, odd maps $S^N\to\cU$ are sections of the bundle with fibre $\cU$
over $\RP^N$ associated with the double covering, Lemma~\ref{lem:topology} says that there is a single
obstruction, in the cohomology group of degree $N$ of\/ $\RP^N$ with coefficients in a local system with
fibre $\ZZ$, and the proof shows that this obstruction vanishes if and only if\/ $\Delta(n,c)$ is even.
\end{remark}

\subsection{From odd maps to linear spaces}

For $d\le\rho(P)$ there are matrices $B_1,\dots,B_d\in M_P(\RR)$ such that
\begin{equation}\label{eq:HR}
      B(x)^\tr B(x)=|x|^2\,I_P\qquad\text{for }B(x)=\sum_{j=1}^dx_jB_j,\quad x\in\RR^d ;
\end{equation}
this is the classical theorem of Hurwitz and Radon, see \cite{ALP}.  Comparing coefficients in \eqref{eq:HR}
we get $B_j^\tr B_j=I_P$ and $B_l^\tr B_j+B_j^\tr B_l=0$ for $l\ne j$.

\begin{lemma}[Linearization]\label{lem:linearize}
Let $d\ge1$, let $P$ be a power of two with $\rho(P)\ge d$, and let $1\le c\le n$.  If there is a
continuous odd map $g\colon S^{d-1}\to M_n(\RR)$ with $\corank g(x)<c$ for all $x$, then there are an
integer $l\ge0$ and a linear map $\psi\colon\RR^d\to M_{n+lP}(\RR)$ such that $\corank\psi(x)<c$ for all
$x\ne0$.  In particular $M(n+lP,c)\ge d$.
\end{lemma}
\begin{proof}
\emph{Step 1: polynomial maps.}  The compact set $g(S^{d-1})$ has a positive distance $\eta$ from the
closed set $\Sigma_c$.  By the Weierstrass approximation theorem there is a matrix $G_0$ of polynomials in
$x_1,\dots,x_d$ with $|G_0-g|<\eta$ on the sphere.  Then $G(x)=\frac12(G_0(x)-G_0(-x))$ also satisfies
$|G-g|<\eta$ on the sphere, because $g$ is odd.  So $\corank G(x)<c$ for $|x|=1$, and every monomial
which occurs in an entry of\/ $G$ has odd degree.

\emph{Step 2: removing a monomial.}  Let $G$ be a square matrix of some size $n'$ whose entries are
polynomials containing only monomials of odd degree, with $\corank G(x)<c$ for $|x|=1$.  Suppose that the
entry in row $p$ and column $p'$ contains a monomial of degree at least $3$; write it as
$x_ix_j\,\omega(x)$, where $\omega$ is a monomial of odd degree (with its coefficient), and let
$T=x_ix_j\,\omega(x)\,e_pe_{p'}^\tr$ be the corresponding matrix.  Fix a unit vector $e\in\RR^P$ and let
$B(x)$ be as in \eqref{eq:HR}.  Consider the matrix of size $n'+P$
\[
      G^+=\begin{pmatrix}G-T&x_i\,e_pe^\tr\\[2pt] -\omega(x)\,B_je\,e_{p'}^\tr&B(x)\end{pmatrix}.
\]
For $|x|=1$ the block $B(x)$ is orthogonal, so the corank of\/ $G^+(x)$ equals the corank of the Schur
complement
\[
     (G-T)+x_i\,\omega(x)\,\bigl(e^\tr B(x)^\tr B_je\bigr)\,e_pe_{p'}^\tr .
\]
Since $B_l^\tr B_j$ is skew-symmetric for $l\ne j$ and $B_j^\tr B_j=I_P$, we have
$e^\tr B(x)^\tr B_je=\sum_lx_l\,e^\tr B_l^\tr B_je=x_j$.  Thus the Schur complement is $G(x)$, and
$\corank G^+(x)=\corank G(x)<c$ for $|x|=1$.  All monomials in the entries of\/ $G^+$ have odd degree.
Compared with $G$, one monomial of degree $s\ge3$ has disappeared, and the new monomials have degree $1$
or $s-2$.

\emph{Step 3: induction.}  Let $s$ be the largest degree of a monomial in the entries of\/ $G$.  If\/
$s\ge3$, apply Step~2 to each monomial of degree $s$ in turn; this produces a matrix in which all
monomials have degree at most $s-2$.  After finitely many repetitions all entries are linear forms.  The
resulting matrix $\psi(x)$ has size $n+lP$, where $l$ is the number of monomials which were removed, and
$\corank\psi(x)<c$ for $|x|=1$, hence for all $x\ne0$.  Finally $\psi$ is injective, because the zero
matrix has corank $n+lP\ge c$.
\end{proof}

\begin{corollary}\label{cor:stable}
For every $c\ge1$ there is an integer $n_0(c)$ such that, for all $n\ge n_0(c)$,
\[
       M(n,c)=c^2\quad\Longleftrightarrow\quad\Delta(n,c)\text{ is odd}.
\]
\end{corollary}
\begin{proof}
If\/ $\Delta(n,c)$ is odd, then $M(n,c)=c^2$ by Proposition~\ref{prop:complex}(c), or trivially if\/
$n=c$.  For $c=1$ we have $\Delta(n,1)=n$ and $M(n,1)=\rho(n)$, which is $1$ exactly for odd $n$.  Let $c\ge2$ and
$d=c^2+1$.  Choose a power of two $P$ which is divisible by $2P_c$ and satisfies $\rho(P)\ge d$.  By
Corollary~\ref{cor:dyadic}(b) the parity of\/ $\Delta(n,c)$ depends only on the residue class of\/ $n$
modulo $P$.  For each residue class in which $\Delta(n,c)$ is even choose a representative $n_1>c$.  By
Theorem~\ref{thm:oddmaps} there is a continuous odd map from $S^{d-1}$ to the $n_1\times n_1$ matrices of
corank less than $c$, and by Lemma~\ref{lem:linearize} there is $l_1\ge0$ with $M(n_1+l_1P,c)\ge d$.
By Lemma~\ref{lem:compare}(c) then $M(n_1+lP,c)\ge d$ for all $l\ge l_1$.  As there are only finitely
many residue classes, the corollary holds with $n_0(c)$ the largest of the numbers $n_1+l_1P$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:attain}}
The description of the pairs $(n,c)$ with odd $\Delta(n,c)$ is Corollary~\ref{cor:dyadic}(b).  If\/
$\Delta(n,c)$ is odd, then $M(n,c)=c^2$ (Proposition~\ref{prop:complex}(c) for $n>c$; the case $n=c$ is
trivial).  Let
$\Delta(n,c)$ be even, so that $n>c$.  If\/ $n-c$ is odd, $M(n,c)\ge c^2+1$ by
Theorem~\ref{thm:wronski}.  If\/ $n$ and $c$ are even, the same holds by Theorem~\ref{thm:circle}.  This
covers all cases in which $n$ or $c$ is even.  If both are odd, $M(n,c)\ge c^2+1$ for $n\ge n_0(c)$ by
Corollary~\ref{cor:stable}.

The integers $n$ with $n\equiv\pm c$ modulo $2P_c$ form one residue class if\/ $c=P_c$ and two classes
otherwise.  Their density is $1/(2c)$ in the first case and $1/P_c$ in the second, and both numbers are
equal to $2^{-1-\lfloor\log_2c\rfloor}$.  \qed
\section{Growth and distribution}\label{sec:growth}

We now prove Theorems~\ref{thm:growth} and~\ref{thm:distribution}.  Recall that
\[
     w_c(j)=2\Bigl\lceil\frac{c-|j|}{2}\Bigr\rceil\quad(|j|<c),\qquad H_c(n)=\max_{|j|<c}\nu(n+j),
\]
and put
\[
     T_c(n)=\sum_{|j|<c}w_c(j)\,\nu(n+j) .
\]
For even $c$ the bound of Theorem~\ref{thm:upper} is $U(n,c)=c+T_c(n)$.

\subsection{Upper bounds for all parities}

\begin{proposition}\label{prop:all-parities}
Let $1\le c\le n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If\/ $c$ is even, then $M(n,c)\le c+T_c(n)$.
\item If\/ $c$ is odd and $n$ is even, then $M(n,c)\le c+1+T_c(n)$.
\item If\/ $c$ and $n$ are odd and $c<n$, then
\[
     M(n,c)\le\min\bigl\{U(n-1,c+1),\,U(n+1,c+1)\bigr\}
         =c+1+T_c(n)+2\min_{\sigma\in\{1,-1\}}\ \sum_{\substack{1\le j\le c\\ j\text{ odd}}}\nu(n+\sigma j).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is Theorem~\ref{thm:upper}.

(b) Here $c+1\le n$, and $M(n,c)\le M(n,c+1)\le U(n,c+1)=c+1+T_{c+1}(n)$.  Since $n$ is even, only even
$j$ contribute to $T_{c+1}(n)$ and to $T_c(n)$, and for even $j$ and odd $c$ we have
$w_{c+1}(j)=c+1-|j|=w_c(j)$.  Hence $T_{c+1}(n)=T_c(n)$.

(c) Here $n\ge c+2$.  By Lemma~\ref{lem:compare}(b), $M(n,c)\le M(n+\sigma,c+1)$ for $\sigma=\pm1$, and
$M(n+\sigma,c+1)\le U(n+\sigma,c+1)$ by Theorem~\ref{thm:upper}, since $c+1$ is even and $c+1\le n-1$.
Now
\[
     U(n+\sigma,c+1)=c+1+\sum_{|i|\le c}w_{c+1}(i)\,\nu(n+\sigma+i) .
\]
Put $j=i+\sigma$.  As $n$ is odd, only odd $j$ contribute; then $i$ is even and
$w_{c+1}(i)=c+1-|j-\sigma|$.  Here $j$ runs through the odd integers between $\sigma-c$ and $\sigma+c$,
that is, through all odd $j$ with $|j|\le c$ except $j=-\sigma c$.  If\/ $j$ and $\sigma$ have the same
sign, the coefficient is $c-|j|+2$.  If they have opposite signs, it is $c-|j|$; this is $w_c(j)$ for
$|j|<c$ and zero for $|j|=c$.  Therefore
\[
     U(n+\sigma,c+1)=c+1+T_c(n)+2\sum_{\substack{1\le j\le c\\ j\text{ odd}}}\nu(n+\sigma j).\qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:growth}}
Let $H=H_c(n)$ and let $j_\ast$ be the offset with $|j_\ast|<c$ and $\nu(n+j_\ast)=H$.

\emph{Lower bound.}  We have $M(n,c)\ge c^2$ by Proposition~\ref{prop:complex}(b), or trivially if\/
$n=c$.  Let $m=n+j_\ast\ge1$.  Then $M(m,1)=\rho(m)=\rho(2^H)$ by \eqref{eq:rho}, and
$M(m,1)\le M(n,c)$ by Lemma~\ref{lem:compare}(b), because $|n-m|\le c-1$.

\emph{Upper bound.}  For $j\ne j_\ast$ we have $\nu(n+j)<\nu(n+j_\ast)$, hence
$\nu(n+j)=\nu\bigl((n+j)-(n+j_\ast)\bigr)=\nu(j-j_\ast)$.  Therefore
\begin{equation}\label{eq:other-valuations}
     \sum_{|j|<c,\ j\ne j_\ast}\nu(n+j)=\nu\bigl((c-1-j_\ast)!\bigr)+\nu\bigl((c-1+j_\ast)!\bigr)\le2c-2 ,
\end{equation}
where we used $\nu(m!)\le m$.  As $w_c(j)\le c+1$ for all $j$,
\[
      T_c(n)\le w_c(j_\ast)\,H+(c+1)(2c-2) .
\]
In the cases (a) and (b) of Proposition~\ref{prop:all-parities} this gives
$M(n,c)\le w_c(j_\ast)H+2c^2+c-1$.  In case (c) we have to bound the additional sum.  Let $j^\circ$ be the
offset at which $\nu(n+j)$ is largest in the bigger window $|j|\le c$, and choose $\sigma$ such that
$\sigma j^\circ\le0$.  Then none of the integers $n+\sigma j$ with $1\le j\le c$ is $n+j^\circ$, and as in
\eqref{eq:other-valuations}
\[
     \sum_{1\le j\le c}\nu(n+\sigma j)\le\nu\bigl((c-j^\circ)!\bigr)+\nu\bigl((c+j^\circ)!\bigr)\le2c .
\]
Hence $M(n,c)\le w_c(j_\ast)H+(c+1)(2c-2)+c+1+4c=w_c(j_\ast)H+2c^2+5c-1$.  The remaining case $n=c$ with
$c$ odd is trivial, since $M(c,c)=c^2$.  This proves the upper bound.

\emph{Consequences.}  By \eqref{eq:rho}, $2H\le\rho(2^H)\le2H+2$.  So
$M(n,c)\ge\max\{c^2,2H\}\ge1+H$, while $M(n,c)\le(c+1)H+2c^2+5c\le(2c^2+5c)(1+H)$.  If\/
$c-|j_\ast|\le2$, then $w_c(j_\ast)=2$ and $2H\le M(n,c)\le2H+2c^2+5c$.  \qed

\subsection{Proof of Theorem~\ref{thm:distribution}}
(a) For $c\le n\le N$ we have $H_c(n)\le\log_2(N+c)$, so
$M(n,c)\le(c+1)\log_2(N+c)+2c^2+5c$ by Theorem~\ref{thm:growth}.  For the lower bound let
$h=\lfloor\log_2N\rfloor$; if\/ $N\ge2c$, then $c\le2^h\le N$ and
$M(2^h,c)\ge\rho(2^{H_c(2^h)})\ge\rho(2^h)\ge2h$.

(b) Choose a power of two $N_d$ with $\rho(N_d)\ge d$.  By Lemma~\ref{lem:compare}(c),
$M(n,c)\ge d$ implies $M(n+N_d,c)\ge d$.  Hence the set of all $n$ with $M(n,c)\ge d$ contains, in each
residue class modulo $N_d$, either no element or all sufficiently large elements.

(c) Let $\theta_d$ be the density of the set $\{n:M(n,c)\ge d\}$, which exists by (b).  For every integer
$K\ge1$,
\begin{equation}\label{eq:truncation}
     \frac1N\sum_{n=c}^NM(n,c)=\sum_{d=1}^K\frac1N\,\#\{n\le N:M(n,c)\ge d\}+\frac1N\sum_{n=c}^N\bigl(M(n,c)-K\bigr)_+ ,
\end{equation}
and the first term on the right tends to $\theta_1+\dots+\theta_K$ as $N\to\infty$.  To estimate the
second term, take $K=(c+1)l+2c^2+5c$ with an integer $l\ge0$.  By Theorem~\ref{thm:growth},
$(M(n,c)-K)_+\le(c+1)(H_c(n)-l)_+$.  The number of\/ $n\in[c,N]$ with $H_c(n)\ge h$ is at most
$(2c-1)(N2^{-h}+1)$, since one of the $2c-1$ integers $n+j$ must be divisible by $2^h$, and it is zero if\/
$2^h>N+c$.  Summing over $h>l$,
\[
     \frac1N\sum_{n=c}^N\bigl(H_c(n)-l\bigr)_+\le(2c-1)\Bigl(2^{-l}+\frac{\log_2(N+c)}{N}\Bigr).
\]
Thus the upper and the lower limit of the left-hand side of \eqref{eq:truncation} differ from
$\theta_1+\dots+\theta_K$ by at most $(c+1)(2c-1)2^{-l}$.  Letting $l\to\infty$ we see that the limit
$\mu_c$ exists and equals $\sum_{d\ge1}\theta_d$.

\emph{Lower bound for $\mu_c$.}  $M(n,c)\ge c^2$ for all $n$, and by Theorem~\ref{thm:attain} we have
$M(n,c)\ge c^2+1$ for all large $n$ outside a set of density $\delta_c$.  Hence
$\mu_c\ge c^2+1-\delta_c$.

\emph{Upper bound for $\mu_c$.}  For a fixed integer $j$ the mean value of\/ $\nu(n+j)$ over $n$ is
$\sum_{h\ge1}2^{-h}=1$.  Moreover
\[
      \sum_{|j|<c}w_c(j)=\sum_{|j|<c}(c-|j|)+\#\bigl\{j:\ |j|<c,\ c-|j|\text{ odd}\bigr\}=c^2+c ,
\]
so the mean value of\/ $T_c(n)$ is $c^2+c$.  For even $c$, Proposition~\ref{prop:all-parities}(a) gives
$\mu_c\le c+c^2+c$.  For odd $c$ we use (b) for even $n$ and (c), with $\sigma=1$, for odd $n$.  The
additional term in (c) is $2\sum\nu(n+j)$ over the $(c+1)/2$ odd integers $j\in[1,c]$; for even $n$ this
sum vanishes, so the mean value of the additional term over all $n$ is at most $c+1$.  Hence
$\mu_c\le c+1+c^2+c+c+1=c^2+3c+2$.  \qed
\section{Open questions}\label{sec:questions}

\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2.2em]
\item \emph{The leading coefficient.}  For $c\ge3$, Theorem~\ref{thm:growth} gives
\[
     2h\ \le\ M(2^h,c)\ \le\ 2\lceil c/2\rceil\,h+O_c(1).
\]
What is the asymptotic behaviour of\/ $M(2^h,c)/h$?  More generally, is the coefficient $w_c(j_\ast)$ in
the upper bound of Theorem~\ref{thm:growth} the right one when $c-|j_\ast|\ge3$?
\item \emph{Odd $n$ and odd $c$.}  If\/ $n$ and $c$ are odd and $\Delta(n,c)$ is even, is
$M(n,c)\ge c^2+1$ for all such $n$, and not only for $n\ge n_0(c)$?  The proof in
Section~\ref{sec:stable} gives no bound for $n_0(c)$.  The first case is $(n,c)=(7,3)$, where we only
know that $9\le M(7,3)\le17$.
\item \emph{Small cases.}  The results of this paper leave $M(4,2)\in\{5,6\}$ and
$M(7,2),M(9,2)\in\{8,9\}$ undecided.  In the first case the question is whether the bound
$c^2+\nu(\Delta(n,c))$ of Theorem~\ref{thm:upper} can be attained when $\nu(\Delta(n,c))\ge2$.
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used in developing and checking the arguments and in preparing the manuscript.

\end{document}